\documentclass[11pt,a4paper,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[inner=28mm,outer=28mm,top=28mm,bottom=28mm,headheight=15pt,
            headsep=6mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{ij}{0069 006A}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{barex}{007C}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{colonequal}{2254}
  \pdfglyphtounicode{tfm:txsys/A}{1D49C}
  \pdfglyphtounicode{tfm:txsys/F}{2131}
  \pdfglyphtounicode{tfm:txsys/K}{1D4A6}
  \pdfglyphtounicode{tfm:txsys/O}{1D4AA}
  \pdfglyphtounicode{tfm:txsys/P}{1D4AB}
  \pdfglyphtounicode{tfm:txsys/Y}{1D4B4}
  \pdfglyphtounicode{tfm:txsyb/E}{1D53C}
  \pdfglyphtounicode{tfm:txsyb/F}{1D53D}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txsyb/Z}{2124}
\fi
\usepackage{microtype,booktabs,enumitem,needspace,fancyhdr,placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,backgrounds,fit,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{183950}
\definecolor{teal}{HTML}{006964}
\definecolor{rust}{HTML}{9C420D}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=ink,
            bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
            pdfdisplaydoctitle=true]{hyperref}
\newcommand*{\paperauthors}{Vladimir Kolmogorov}
\newcommand*{\paperaffiliation}{Institute of Science and Technology Austria (ISTA)}
\newcommand*{\paperemail}{vnk@ist.ac.at}
\hypersetup{
 pdftitle={A blossom algorithm for weighted edge CSPs over even delta-matroids},
 pdfauthor={\paperauthors},
 pdfsubject={Combinatorial optimization and constraint satisfaction},
 pdfkeywords={valuated delta-matroid, weighted edge CSP, planar VCSP, parity inequality, matching}}
\usepackage{bookmark}
\setlist{topsep=4pt,itemsep=2.5pt,parsep=0pt,leftmargin=*}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcounter{algorithm}
\theoremstyle{definition}
\newtheorem{invariant}[theorem]{Invariant}
\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\addvspace{.58\baselineskip}\noindent\textbf{#1}\enspace}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathbin{\triangle}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\ind}[1]{\mathopen{[}#1\mathclose{]}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\diff}{\operatorname{diff}}
\newcommand{\Opt}{\operatorname{OPT}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newif\iffullpaper
\ifdefined\AlgorithmOnly
  \fullpaperfalse
  \hypersetup{pdfsubject={Algorithm and proof},
              pdfkeywords={valuated delta-matroid, weighted edge CSP, matching}}
\else
  \fullpapertrue
\fi
\begin{document}
\date{}
\thispagestyle{plain}
\pdfbookmark[0]{Weighted edge CSPs over even delta-matroids}{title}
\begin{center}
  \vspace*{-3\baselineskip}
  {\fontsize{21}{24.5}\selectfont\bfseries
   A blossom algorithm for weighted edge CSPs\\
   over even delta-matroids\par}
  \medskip
  \iffullpaper\else
    {\itshape Algorithm and proof\par}\medskip
  \fi
  {\large\paperauthors\par}
  {\small\paperaffiliation\par}
  {\small\href{mailto:\paperemail}{\texttt{\paperemail}}\par}
\end{center}

\begin{abstract}
\fontsize{9.6}{11.3}\selectfont
The  \emph{Boolean Edge CSP} problem asks to find a satisfying assingment 
for given a set of constraints where each variable occurs exactly twice.
Equivalently, the goal is
to assign Boolean labels to the edges of an undirected graph so that at each vertex 
the labels of its incident edges satisfy a prescribed relation. In the weighted version, 
one seeks a satisfying assignment minimizing the total weight of the edges labeled 1.

When each vertex requires exactly one incident edge to have label 1, we recover the perfect matching problem. 
Both its weighted and unweighted versions can be solved by Edmonds' classical blossom algorithms.

Kazda, Kolmogorov and Rol\'inek~\cite{kkr} gave a polynomial-time algorithm for the feasibility problem when each
constraint relation is an \emph{even delta-matroid}. We extend their result by giving a deterministic strongly polynomial
algorithm for the weighted problem with explicitly listed even delta-matroid constraints.
It combines a variant of the blossom contraction in~\cite{kkr} with a primal–dual method that assigns prices to nested blossoms.
Our algorithm also allows local costs given by valuations of these delta-matroids.

\end{abstract}

\begingroup
\footnotesize
\setlength{\leftskip}{15mm}
\setlength{\rightskip}{15mm}
\pdfbookmark[1]{AI disclosure}{ai-disclosure}
\noindent\textbf{AI disclosure.}\enspace
The author studied the topic of even delta-matroids extensively in 2017.
He resumed these investigations in October 2026, and had extensive interactions
with OpenAI Codex \texttt{gpt-5.6-sol}.
On December 15, 2026, Codex \texttt{gpt-6.3-astra} developed the weighted
algorithm presented here, generated the proofs and wrote this paper. The author has not yet verified the results.\par
\endgroup

\section{Introduction}\label{sec:intro}

Suppose that every vertex of a graph has a list of allowed subsets
of its incident edges. Can we find a minimum-weight edge set whose
restriction to each vertex is on its list? Lists of singletons give
perfect matching. We consider lists that form even delta-matroids.
Examples are the bases of a matroid and the family of all subsets of
a given parity. We also allow a cost for each entry of a list.

This is an \emph{edge CSP}. The variables are the edge bits and
each occurs twice, once at each end. Kazda, Kolmogorov and
Rol\'inek~\cite{kkr} solved the feasibility problem. When the ends
can choose their bits independently, their algorithm minimizes the
number of disagreements. Here the ends must agree, and we optimize
the cost of their common choices.

\subsection{Problem and result}

Let $G=(V,E)$ be a multigraph with $m$ edges. We call a vertex a
\emph{factor} and its incidences \emph{ports}. A loop has two distinct
ports. Identify a word on the ports $P_i$ of factor $i$ with the set
of its ones. Write $|x|$ for the number of ones and $x\dd S$ for the
word obtained by toggling the ports in $S$.

An \emph{even delta-matroid} on $P$ is a nonempty family
$\F\subseteq\{0,1\}^P$ of constant parity with the following
exchange property~\cite{bouchet,bc}. For $x,y\in\F$ and $a\in x\dd y$,
there is a $b\in(x\dd y)\setminus\{a\}$ with $x\dd\{a,b\}\in\F$.
The common parity may be odd. A \emph{valuation} $f\colon\F\to\Q$
requires that $b$ can be chosen with both toggles feasible and
\begin{equation}\label{eq:exchange}
 f(x)+f(y)\ \ge\ f(x\dd\{a,b\})+f(y\dd\{a,b\}).
\end{equation}
We use the minimization convention for the axiom of Dress and
Wenzel~\cite{dw}. By Wenzel's strong exchange theorem~\cite{wenzel},
the zero function is a valuation on every even delta-matroid.

At each factor $i$ the input lists the rows of an even delta-matroid
$\F_i$ with a valuation $f_i$. Write $X|_i$ for the word obtained by
copying each edge bit to its ports at $i$. Given $w\in\Q^E$, we seek
\begin{equation}\label{eq:opt}
 \Opt=\min\left\{\sum_{e\in E} w_e X_e+\sum_{i\in V} f_i(X|_i)
             \ \middle|\ X\in\{0,1\}^E,\ X|_i\in\F_i\quad(i\in V)\right\}.
\end{equation}
A missing row is forbidden. We take $\min\varnothing=+\infty$ and
reject an empty input table immediately. The ordinary edge-weighted
case has $f_i=0$ at every factor.

\begin{theorem}[Weighted edge CSP]\label{thm:main}
For explicitly listed tables there is a deterministic strongly
polynomial algorithm for~\eqref{eq:opt}. It returns an optimal
assignment or certifies infeasibility. It makes $O((m+1)^3)$ price
updates, counting a simultaneous change of prices as one update.
\end{theorem}

The algorithm assumes~\eqref{eq:exchange}. One can check it directly
on pairs of rows. The lists may have arbitrary arity and need no
linear representation. With membership queries alone, even feasibility
can require exponentially many queries~\cite{jk,kkr}.
\iffullpaper
We recall the obstruction in Section~\ref{sec:scope}.

For $r=\sum_i|\F_i|$ and maximum arity $\Delta$, the faster
implementation in Section~\ref{sec:implementation} uses
$O((m+1)^2(1+m+r)(\Delta+\log(m+2)))$ arithmetic, comparison and
indexing operations. The cubic bound on price updates is tight for
this search even when the arities are bounded and all $f_i$ vanish
(Appendix~\ref{app:sharp}).
\fi

\subsection{Why one bit suffices}

We first replace edge agreements by \emph{demands}. Each demand
asks for exactly one of its ports to be selected. As in
Edmonds' matching algorithm~\cite{edpaths,edpoly}, we start with
some demands empty. Each factor chooses a row of minimum reduced cost.
The search tries to cover two more demands by exchanging pairs of
ports along a path. There are two obstacles.

\lead{Repeated visits.}
A path can visit a factor several times. Even if each exchange alone
preserves optimality, the exchanges together might be infeasible.
We perturb the cost of each port separately. A tie then gives one
equation per port. A rank argument shows that the path exchanges
are independent choices. When the search collides with itself, the
same argument isolates a cycle that we can contract.

\lead{Hidden choices.}
An incident factor reports one bit for the contracted cycle, the
parity of its changes from a reference word. Any solution sets an
odd number of these bits. Thus at a positive price per selection
we can count on payment for at least one. To attain this bound we
need \emph{exactly} one, and we must also satisfy the demands inside
the cycle. Two disjoint cycles may
share a factor. We resolve the newer cycle first. Once its choices
are fixed, the equations determine where the selection enters the
older cycle. Exchange lets us toggle the remaining pairs freely.

Sections~\ref{sec:local} and~\ref{sec:algorithm} give the reduction
and algorithm. Sections~\ref{sec:searchproof} and~\ref{sec:lifting}
justify the path and cycle operations. Section~\ref{sec:complexity}
proves termination and Theorem~\ref{thm:main} by counting how often
a demand can enter the search.

\subsection{Context\iffullpaper{} and further results\fi}

Rol\'inek~\cite[Open Problem 3.7.4]{rolinek} asked for a weighted
analogue of the edge CSP algorithm of Kazda, Kolmogorov and
Rol\'inek~\cite{kkr}. Shao and \v Zivn\'y~\cite[p.~57:4]{sz}
singled out the edge-weighted case as open. For linear representations
see Geelen, Iwata and Murota~\cite{gim} and Koana and
Wahlstr\"om~\cite{kw} on delta-matroid parity, and Iwata and
Kobayashi~\cite{ik} on weighted matroid parity.

\iffullpaper
\lead{Certificates.}
Section~\ref{sec:certificates} gives a min--max theorem on the input
graph. The parity inequalities describe the convex hull of feasible
edge assignments after projection. At prescribed local row distributions,
finding a violated inequality is NP-hard even for three factors.

\lead{Applications.}
Section~\ref{sec:vcsp} proves Fulla's conjecture~\cite[Conjecture~4.28]{fulla}
for explicit tables, in particular for every fixed finite language.
Combining it with the cyclic difference construction of Dvo\v r\'ak
and Kupec~\cite{dk} and Fulla's hardness results gives the planar
dichotomy. Section~\ref{sec:compact} treats certain compact tables
and integer variables occurring at most twice.

\lead{Disagreements.}
Section~\ref{sec:disagree} gives a second min--max theorem, for
independently chosen ends and nonnegative disagreement penalties.
With just two factors it yields a separation criterion and a formula
for the diameter of an arbitrary even delta-matroid.
\fi

\section{Demands and exchanges}\label{sec:local}

\subsection{One selection per demand}\label{sec:normalize}

Choose a first end of each edge and charge its cost to that end.
At each factor complement the ports of any one feasible row, carrying
the costs along. All rows now have even weight and the empty row is
available. The two bits on an edge must be equal if their complement
flags agree and opposite otherwise.

A \emph{demand} requires exactly one incident port to be selected.
Replace each edge by a path of demands, using a zero-cost factor
with rows $00,11$ between consecutive demands. One demand enforces
opposite bits and two enforce equal bits. For opposite bits of a loop
use three demands. Thus a factor has at most one port at any demand.
Either end determines all internal choices, so this is a cost-preserving
bijection of solutions.

Write $n$ for the number of demands, $m\le n\le3m$. These demands
will be the \emph{leaves} of a forest. Write $b$ for a \emph{base row}
of any normalized factor $i$, including the new factors, and $g_i(b)$
for its cost. Give each of the $2n$ base ports its own infinitesimal.
More precisely, pad $b$ with zeros at other factors to get $\widehat b$
and use the lexicographically ordered cost
\begin{equation}\label{eq:perturb}
             \widetilde g_i(b)=(g_i(b),\widehat b)\in\Q^{1+2n}.
\end{equation}
The first coordinate is the primary cost. For any finite family of
comparisons we can read these vectors as scalars by taking their dot
product with $(1,\varepsilon,\ldots,\varepsilon^{2n})$ for sufficiently
small rational $\varepsilon>0$. This preserves strict comparisons and
equalities. We keep the vectors because a tie then gives an equation
in each port coordinate.

\subsection{Which pairs can be toggled?}

Adding linear costs, complementing ports, fixing bits and taking
products with costs added all preserve~\eqref{eq:exchange}. We call
fixing bits \emph{pinning}. The minimizers of a nonempty table form
an even delta-matroid, since exchanging between two minima gives two
minima.

At a word $x$ of an even delta-matroid $F$, its \emph{pair graph}
has the ports as vertices and the pairs $ab$ with $x\dd\{a,b\}\in F$
as edges. We write $ab$ for $\{a,b\}$ when convenient.
\iffullpaper
Appendix~\ref{app:strong} recalls a proof of strong exchange.
\fi

\begin{lemma}\label{lem:local}
At any $x\in F$ the following hold.
\begin{enumerate}
\item For every $y\in F$, the difference $x\dd y$ splits into
disjoint edges of the pair graph at $x$.
\item The choices on distinct connected components of this graph
are independent. That is, $F$ is the product of its projections on
the components.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), use strong exchange between $x$ and $y$. Record the pair
at $x$ and change only $y$. Repeat until $y=x$. Thus the parity in each
component is constant over $F$.

For (ii), prescribe an attainable subword on each component and choose
a row agreeing with the most prescribed bits. At any disagreement,
exchange toward a row realizing that component's prescription.
The partner must lie in the same component by parity. Both changes
improve agreement, a contradiction.
\end{proof}

Thus a linear objective that improves at some row improves on a pair
at $x$. Pinning some ports to their values in $x$ simply deletes
those vertices from the pair graph.

\subsection{Replacing ports by one bit}\label{sec:projection}

\begin{lemma}[Parity projection]\label{lem:projection}
In a table satisfying~\eqref{eq:exchange}, replace the word $h$ on
a set of ports by the bit
$z=|h\dd a|\bmod 2$ for a fixed reference $a$, minimizing over $h$.
The resulting costs satisfy~\eqref{eq:exchange}. The same holds if
we also require
\begin{equation}\label{eq:star}
                            |h\dd k|=z
\end{equation}
for any fixed $k$ of the same parity as $a$.
\end{lemma}
\begin{proof}
We use the elementary aggregation theorem of Kobayashi, Murota and
Tanaka~\cite[Lemma~10]{kmt}. Its Boolean specialization lets us identify
two ports and minimize them out, replacing $f(x,p,q)$ by
$\min\{f(x,0,0),f(x,1,1)\}$. Indeed, on Boolean vectors the jump
M-convex exchange axiom is~\eqref{eq:exchange}. Complement $q$,
aggregate the two coordinates by their sum and pin the sum to one.
The statement applies to our finite vector costs by the scalar
interpretation of~\eqref{eq:perturb}.

Take the product with the zero-cost table of allowed pairs $(h,z)$
on fresh ports. For unrestricted projection this table is a parity
class. For~\eqref{eq:star} its rows are $(k,0)$ and
$(k\dd\{j\},1)$ for single ports $j$, a complemented exactly-one
table. Both are even delta-matroids. Identify each original port
with its copy and eliminate the pair.
\end{proof}

We call~\eqref{eq:star} a \emph{star} with center $k$. It prescribes
$k$ at output zero and allows its one-port neighbors at output one.
The search uses unrestricted projection. Stars will justify undoing
projections in Section~\ref{sec:lifting}.

\section{The algorithm}\label{sec:algorithm}

We keep the base rows throughout. Contracting a cycle adds one column
of bits to the tables. Opening the cycle removes that column. Which
columns the search can see is specified by a forest.

\subsection{The forest and the lower bound}\label{sec:forest}

The leaves are the original demands of the normalized instance.
Internal nodes are \emph{blossoms}, ordered by creation time even in
different trees. The roots are the \emph{active demands} $\A$.
A factor is incident to a node if it has a port at some leaf below
it, including the node itself.

At a leaf $u$, $z_{iu}(b)$ is the port bit of base row $b$ at factor
$i$. At a blossom $B$, collect the bits of its children in a word
$h_{iB}$ and compare it with a reference $a_{iB}$ chosen at contraction.
Thus
\begin{equation}\label{eq:view}
 h_{iB}(b)=(z_{iu}(b))_{u\in\ch(B)\ \mathrm{incident\ to}\ i},
 \qquad z_{iB}(b)=|h_{iB}(b)\dd a_{iB}|\bmod 2 .
\end{equation}
Absent ports are omitted and count as zero in sums. The references
will satisfy
\begin{equation}\label{eq:odd}
                \sum_i |a_{iB}|\equiv |\ch(B)|-1\pmod 2 .
\end{equation}
Consequently \emph{any solution selects an odd number of ports at
every node}. This holds at the leaves. If it holds at the children,
their total parity differs by one from that of the references.

Give each node a price $p_u$, free at leaves and nonnegative at
blossoms. Only active prices move. For each factor take the minimum
reduced cost, charging for selections at \emph{all} nodes,
\begin{align}
 c_i(b)&=\widetilde g_i(b)-\sum_u p_u z_{iu}(b),
 &\mu_i&=\min_b c_i(b),\label{eq:reduced}\\
 L&=\sum_u p_u+\sum_i\mu_i .&&\label{eq:bound}
\end{align}
Every solution pays back exactly one price per leaf and at least one
per blossom. Hence $L$ is a lower bound. Minimizing rows that cover
every node exactly once attain it.

Only the bits $z_{i\A}(b)$ are \emph{visible}. Call a visible word
\emph{tight} if it has a \emph{witness}, a base row $b$ with that word
and $c_i(b)=\mu_i$. The family $T_i$ of tight words is an even
delta-matroid. Indeed, project from the leaves upwards by
Lemma~\ref{lem:projection}, subtracting each linear price as its bit
is formed. The resulting visible table gives the least reduced cost
at each word.

We maintain $x\in\prod_i T_i$ with each active occupancy
$\nu_u(x)=\sum_i x_{iu}$ either zero (\emph{empty}) or one
(\emph{covered}). Other tight assignments in the proof can have
double selections. Initially $x=0$ and all nodes are leaves.
Give each leaf primary price $-2-\max_i(\max g_i-\min g_i)$ and
zero secondary prices, taking the maximum range as zero if there
are no factors. This makes the empty rows tight.

\begin{figure}[!ht]
\hrule
\smallskip
\refstepcounter{algorithm}\label{alg:main}
\bookmark[dest=algorithm.1,level=3]{Algorithm 1. Minimum-cost assignment}
\noindent\textbf{Algorithm \thealgorithm}\quad Minimum-cost assignment in demand form
\smallskip\hrule
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em,itemsep=3pt]
\item Initialize the forest, prices and $x$ as in Section~\ref{sec:forest}.
\item If there is no empty demand, lift $x$ at all blossoms, undo the
normalization and return. Otherwise choose an empty root $r$.
\item Run a new signed search from $r$ at the current $x$.
\item On a collision, contract the cycle as in Section~\ref{sec:shrink}
and go to step 3.
\item On a target contact, augment and go to step 2.
\item Add passive labels and find the bounds~\eqref{eq:step}.
If there are none, return infeasible with the forest and direction $d$.
\item Take the price step. If a blossom price fell to zero, open that
blossom using the witnesses of $x$ from the start of the step.
Go to step 3.
\end{enumerate}
\hrule
\end{figure}

Algorithm~\ref{alg:main} proceeds in phases. A phase starts at
one empty demand $r$, the search root. All other empty demands
are \emph{targets}. The goal is to cover $r$ and one target.
We rebuild the search tree after each operation. The contraction
forest persists. Fix a total order to break ties throughout.

\subsection{Search from one empty demand}\label{sec:search}

A \emph{tight pair} at $x_i$ is an edge of the pair graph of $T_i$
at $x_i$. It joins two distinct active demands $u,v$ and remembers
the factor $i$. These edges form the search graph. The change in
occupancy from toggling its port at $u$ is $\sigma_{iu}=1-2x_{iu}$.

Label $r$ by $+1$. At a demand labeled $d_u\in\{+1,-1\}$, a port
\emph{sends} if $\sigma_{iu}=d_u$ and \emph{receives} otherwise.
Thus an incoming and an outgoing toggle cancel. Follow every tight
pair from a sending port. At its other end $v$ do the following.
\begin{itemize}
\item At a target, record the contact and leave the target unlabeled.
\item At an unlabeled covered demand, set $d_v=-\sigma_{iv}$ and
make this edge its parent edge. The new port receives.
\item At a labeled demand, stop with a \emph{collision} if the port
sends. Otherwise ignore the edge.
\end{itemize}
Process the sends of new labels as well. If the search finishes
without a collision but with a contact, toggle all pairs on the tree
path from $r$ to that contact, including the final pair to the target.
This \emph{augmentation} covers both ends and preserves all internal
occupancies. Section~\ref{sec:searchproof} proves tightness.

\subsection{Contracting a cycle}\label{sec:shrink}

At a collision the paths to the two sends have a common initial
path, the \emph{stem}, ending at $s$. After this split the two paths
and the collision edge form a cycle, possibly of length two.
One path may end at $s$. Both cycle edges at $s$ send there.

We need a cycle of disjoint port pairs and a tight reference
assignment $\bar x$.
\begin{itemize}
\item For distinct sending ports at $s$, keep the cycle and toggle
the stem in $x$ to get $\bar x$.
\item For a common sending port $c$, write the two pairs as $ca,cb$.
Omit $s$ from the cycle and replace these pairs by $ab$ at the same
factor. Toggle the stem and $ca$ to get $\bar x$
(Figure~\ref{fig:collision}).
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 v/.style={circle,draw=ink,fill=white,minimum size=6.4mm,inner sep=.3pt,font=\small},
 arm/.style={ink,line width=.9pt},
 stem/.style={black!65,densely dashed,-{Latex[length=1.6mm]}},
 special/.style={teal,line width=1.45pt},
 lab/.style={font=\small,text=teal,fill=white,inner sep=1pt}]
\foreach \x in {0,8.0}{
 \begin{scope}[xshift=\x cm]
 \node[v] (r) at (0,0) {$r$};
 \node[v] (s) at (1.55,0) {$s$};
 \node[v] (u) at (3.4,1.03) {$u$};
 \node[v] (v) at (3.4,-1.03) {$v$};
 \node[v] (p) at (5,0.64) {};
 \node[v] (q) at (5,-0.64) {};
 \draw[stem] (r)--(s);
 \draw[arm] (u)--(p) (q)--(v);
 \draw[line width=1.2pt,rust] (p)--(q);
 \ifdim\x pt=0pt
   \draw[special] (u)--node[lab,above left=-1pt] {$ca$} (s)
                       --node[lab,below left=-1pt] {$cb$} (v);
   \node[font=\small] at (2.65,-1.73) {Two sends at port $c$ of $s$};
 \else
   \draw[stem] (s)--node[lab,above left=-1pt] {$ca$} (u);
   \draw[special] (u)--node[lab,right=1pt] {$ab$} (v);
   \node[font=\small] at (2.65,-1.73) {Extended stem and shorter cycle};
 \fi
 \end{scope}
}
\draw[-{Latex[length=2.2mm]},black!55] (6.02,0)--(7.05,0);
\end{tikzpicture}
\caption{A collision with a common sending port. Circles denote demands.
The edge on the far right of each cycle is the collision edge. Once $ca$
has been toggled in the reference, toggling $ab$ yields the alternative
obtained by using $cb$.}
\label{fig:collision}
\end{figure}

Let $S$ be the demands on the resulting cycle. Make them the children
of a new blossom $B$ of price zero, freezing their prices. At each
factor $i$ record $a_{iB}=\bar x_i|_S$ and its cycle pairs
$\mathcal P_{iB}$. We will show that every child but one has one
selection in the reference. The exception has zero or two. All
selections at the children are on cycle ports. This gives
\eqref{eq:odd}.

Project the maintained $x$ itself by~\eqref{eq:view}. The reference
serves only to define this projection and to undo it later. If
$r\in S$, the new root is $B$.

\Needspace{7\baselineskip}
\lead{A triangle.}
Consider the tight pairs $ab,bc,ac$ at three different factors in
Figure~\ref{fig:disjoint}. Each factor can choose its pair or nothing.
Suppose $ab$ is selected and $c$ is empty. Follow both sends from
$c$. They label $a,b$ by $-1$, so $ab$ sends at both ends.
Contract the triangle. Each of its three factors now reports zero
for either choice, since toggling a pair preserves parity. If an
outside factor later covers $a$, we can complete the triangle by
choosing $bc$. Section~\ref{sec:example} shows why even finding
which of $a,b,c$ is covered can require care.

\subsection{Prices and opening}\label{sec:direction}

With neither a collision nor a contact, use the labels as speeds for
the prices. We need one precaution. At each incident factor a blossom
must retain a tight alternative with bit zero. This matters only at
the unique selected port of a covered blossom.

\lead{Passive rule.}
At an unlabeled covered blossom $B$, inspect all tight pairs at its
selected port. If every other end already receives, label $B$ by
$-1$. Repeat to exhaustion. These \emph{passive} labels have no parent
edge. All remaining speeds, including those at inactive nodes, are zero.

\lead{Step length.}
Increase prices from $p$ to $p+\theta d$. For a base row $b$ at $i$
write $G_i(b)=\sum_{u\in\A}d_u(z_{iu}(b)-x_{iu})$. Its slack above
$x_i$ changes by $-\theta G_i(b)$. Take the minimum of
\begin{equation}\label{eq:step}
       \frac{c_i(b)-\mu_i}{G_i(b)}\quad(G_i(b)>0),
       \qquad
       p_B\quad(B\in\A\text{ a blossom with }d_B=-1).
\end{equation}
An empty list certifies infeasibility. If a blossom price falls to
zero, \emph{open} it even in a tie with a row bound. Reveal the
children with their frozen prices and delete the blossom. The lift
in Section~\ref{sec:liftprocedure} covers the children while preserving
every other active bit. It uses witnesses of $x$ from the start of
the step. All rows with the same visible word have the same gain.

We call a state \emph{positive} if every blossom price is strictly
positive in lexicographic order. The only exceptions will be the instant after a contraction
and the instant before an opening.

\section{Why the search works}\label{sec:searchproof}

Our key observation is a limit on the number of independent tight
pairs that can use a set of demands. A path nearly attains the limit.
A collision attains it. This leaves too little room for exchanges at
a repeated factor to interfere with one another.

\subsection{One equation per frozen price}\label{sec:rank}

Each blossom $B$ contributes a block of frozen prices, one per child.
It also records one pair per edge of its cycle. These pairs are
disjoint on ports, and their number equals the number of children.
Write $\Delta$ for the second value minus the first in a comparison
of two base rows at one factor.

\begin{invariant}[Comparison equations]\label{inv:records}
For each recorded pair $e\in\mathcal P_{iB}$ there are two rows at
$i$ of equal reduced cost, giving
\begin{equation}\label{eq:record}
                 \Delta\widetilde g_i=\sum_u p_u\Delta z_{iu}.
\end{equation}
They agree on the active ports and on the child vectors of all newer
blossoms. At $B$ their child vectors are $a_{iB}$ and $a_{iB}\dd e$.
\end{invariant}

These rows need only tie. They can cease to be minima. The equations
persist while active prices move, and need never be stored. We obtain
them at contraction and recover them after opening in
Section~\ref{sec:maintenance}.

Call a demand \emph{unperturbed} if its price has zero secondary
coordinates. This includes a demand at price zero. View a pair in
two ways. Its incidence vector over $\Ftwo$ specifies two \emph{ports},
keeping different factors separate. Its price equation has signed
coefficients on two \emph{demands}, one coefficient for each bit
change.

\begin{lemma}[Rank]\label{lem:rank}
Under Invariant~\ref{inv:records} the comparison equations form a
nonsingular system on the frozen prices. Tight pairs independent
over $\Ftwo$ on the visible ports give independent coefficient rows
over $\Q$ on the active prices, even after deleting unperturbed columns.
\end{lemma}
\begin{proof}
Let $P$ have one row per node, containing the secondary coordinates
of $p_u$. Any two tying rows, including witnesses of a tight pair,
satisfy
\begin{equation}\label{eq:matrix}
                      (\Delta z_{iu})_u P=\Delta\widehat b .
\end{equation}
Consider the comparison equations followed by the proposed tight
pairs. Their right sides are independent modulo two. Indeed,
by~\eqref{eq:view} all bit differences are linear modulo two in the
base port differences. Project a dependence onto the visible ports
to eliminate the tight pairs. Then project onto the individual child
ports of the newest remaining blossom. Older comparisons vanish
there and its own pairs are disjoint, a contradiction.

Thus the right sides are independent over $\Q$. So are the coefficient
rows on the left, even without the zero rows of $P$. The comparison
rows alone are square on the frozen columns and zero on active ones.
Eliminating the frozen columns gives the result.
\end{proof}

We use two consequences.
\begin{itemize}
\item In a connected component of the search graph at most one demand
is unperturbed. Indeed a spanning tree on $a$ demands gives $a-1$
pairs independent even on demands. If a subgraph on $k$ demands has
$k$ pairs independent on ports, the component has no unperturbed
demand. Extend these pairs by one edge to each further demand.
\item Compare two tight assignments. Let $D$ be the demands with a
changed port and $q$ the number of unperturbed demands in $D$.
By Lemma~\ref{lem:local}(i) the changes split into disjoint pairs,
independent on ports. Thus
\begin{equation}\label{eq:capacity}
              \#\{\text{changed visible ports}\}\le 2(|D|-q).
\end{equation}
When comparing with $x$, the changes are even in number in each
search component, since the pairs are search edges.
\end{itemize}
\iffullpaper

The rank bound also gives a structural observation. Split each factor
into the components of its pair graph at $x_i$. In the bipartite graph
joining split factors to their demands, each component is a tree or
has just one cycle. Indeed, $\ell$ ports at $h$ split factors yield
$\ell-h$ independent pairs by taking spanning trees. With $a$ demands,
$\ell-h\le a$.
\fi

\subsection{Paths and collisions}\label{sec:paths}

Assume the comparison equations and that all targets are leaves at
their initial prices. Later we check both assumptions by induction.

\begin{lemma}[Path toggles]\label{lem:paths}
After a search without a collision, every path in the tree from $r$,
optionally extended by one contact edge to a target, can be toggled
simultaneously to give tight words.
\end{lemma}
\begin{proof}
The pairs are disjoint on ports since the two path ports at an
internal demand have opposite bits. Give a target on the path the
temporary label $-1$. Pin all ports off the path to their values in
$x$. Among the remaining tight words at each factor maximize the
sum of the selected ports' labels. The row $x_i$ is a maximizer.
Indeed, no pair joins two sends, so no pair improves the sum, and
Lemma~\ref{lem:local}(i) applies. Every path pair preserves the sum.

In these maximizing families the only pairs at $x$ are the path
pairs. An extra pair would join two different path pairs, giving a
forest of $\ell+1$ edges on ports for a path of length $\ell$.
By Lemma~\ref{lem:rank} their price rows would be independent.
But all these rows are supported on the $\ell+1$ path demands and
orthogonal to the nonzero label vector, so their rank is at most
$\ell$. Now Lemma~\ref{lem:local}(ii) lets us toggle all the path
pairs independently.
\end{proof}

In particular a contact gives the promised augmentation. A path to
a covered $u$ changes the occupancies by $+1$ at $r$ and $-d_u$ at
$u$ only. For $d_u=-1$ this gives a tight assignment selecting $u$
twice.

For each factor on a contraction define the possible reference
variants, called \emph{centers},
\begin{equation}\label{eq:cube}
 \K_{iB}=\left\{a_{iB}\dd\bigcup_{e\in J}e:
                                J\subseteq\mathcal P_{iB}\right\}.
\end{equation}
With no pair at $i$ there is just one center.

\begin{lemma}[Cycle and reference]\label{lem:cycle}
The contraction in Section~\ref{sec:shrink} has at least two children
and the stated reference occupancies. Keeping all ports outside the
cycle as in $\bar x_i$, each center in $\K_{iB}$ gives a tight word.
The contraction preserves Invariant~\ref{inv:records}, tightness of
the maintained assignment and the number of empties.
\end{lemma}
\begin{proof}
Before the possible shortcut, the union of stem and cycle has as
many edges as demands. Only the two sends at $s$ can share a port.
All other consecutive pairs meet at opposite bits. Thus on ports we
have disjoint edges and possibly a path $acb$. Its ends are distinct
since a tree edge cannot be the collision edge. In this last case
$a,b$ are at the same factor and hence at distinct demands. The
shortcut leaves at least two children.

Pin all ports outside these demands to $x$. No tight pair at $x$
can join distinct components of this port forest, including isolated
ports. It would extend the forest and give more independent pairs
than demand columns. By Lemma~\ref{lem:local}(ii) the separate edges
toggle freely. In the possible component $acb$ we may choose either
$ca$ or $cb$ independently of the rest. After choosing $ca$, the
other choice toggles $ab$. This proves tightness of $\bar x$ and
all the claimed variants.

Two distinct sends at $s$ are both unselected, since their bits agree
and $s$ has at most one selection. Toggling the stem leaves $s$ empty,
also when $s=r$. For a common send, the extended stem covers the root
and leaves zero or two selections at the demand of $a$. Every other
cycle demand has its single selection on the cycle. This proves
\eqref{eq:odd}.

At price zero the new tight words are exactly the projections of the
old ones. If the root is contracted then $\bar x=x$ and $B$ is empty.
Otherwise $x$ and $\bar x$ differ on just one child port of $S$.
The image of $x$ covers $B$ and leaves $r$ empty, while the image of
$\bar x$ covers $r$ and leaves $B$ empty. Their other occupancies agree.

For each new comparison take witnesses of the reference and its
toggle by that pair. The new bit agrees since two child bits changed.
Older comparisons agreed at every formerly active port, so still work.
\end{proof}

\subsection{The direction and its stopping events}\label{sec:priceproof}

In a search with no collision or contact, temporarily set all
unlabeled speeds to zero. Every tight pair $uv$ at $x_i$ satisfies
\begin{equation}\label{eq:dir}
                          \sigma_{iu}d_u+\sigma_{iv}d_v\le 0 ,
\end{equation}
since every sender has only receivers as partners. Thus by
Lemma~\ref{lem:local}(i) each $x_i$ maximizes $\sum_{u\in\A}d_uy_{iu}$
over $y_i\in T_i$. The same facts hold after the passive rule. Each
new sender is the selected port of a newly labeled blossom, and
the rule checks precisely that all its partners already receive.

\begin{lemma}[First search after contraction]\label{lem:newborn}
Immediately after forming $B$, the next search has no collision or
target contact and labels $B$ by $+1$.
\end{lemma}
\begin{proof}
If $B$ is not the root, compare the images of $\bar x$ and $x$.
Their occupancies differ by one at $r$ and $B$ only. The component
parity observation after Lemma~\ref{lem:rank} puts them in the same
search component. In either case this component contains the
unperturbed price $p_B=0$. It contains no target, since target prices
are also unperturbed. Nor can it contain a collision. As in the
proof of Lemma~\ref{lem:cycle}, the stem and cycle of a collision
would supply as many independent pairs as demands in their union.

Use the search labels alone, with zeros elsewhere. If $B\ne r$,
the projected reference has total directional gain $1-d_B$ over
the maintained assignment. By~\eqref{eq:dir} this is nonpositive.
Thus $d_B=1$, which also holds if $B=r$.
\end{proof}

The following condition will connect the price rule to the recovery
of hidden choices.
\begin{invariant}[Zero alternatives]\label{inv:zero}
At each factor $i$ incident to an active blossom $B$ some word of
$T_i$ has bit zero at $B$.
\end{invariant}

At an unselected port we may use the current word. At a selected port
the invariant and exchange give at least one incident tight pair.
In particular the passive test is nonvacuous. The invariant is preserved
by an augmentation, which does not change $T_i$, and by a contraction,
using projection for the other active blossoms and the reference for
the new one.

\begin{lemma}[Price step]\label{lem:move}
Suppose the comparison and zero-alternative invariants hold when a
price step is taken. If there is a zero-price blossom, suppose it has
just been created. Then every bound in~\eqref{eq:step} is strictly
positive. Up to and including a finite endpoint, $x$ stays tight
and every active blossom retains its zero alternatives. At most one
blossom falls to zero, and it is covered. With no finite bound the
instance is infeasible.
\end{lemma}
\begin{proof}
A tight row cannot have positive gain by~\eqref{eq:dir}. A newly
created blossom has positive speed by Lemma~\ref{lem:newborn}.
This proves strict positivity. The slack of any row relative to a
witness of $x_i$ changes by $-\theta G_i(b)$, proving the step rule.

A tight pair with equality in~\eqref{eq:dir} stays tight throughout
the step. We find one such pair at every selected blossom port.
If the label is $+1$, the incoming tree edge receives at that port.
If it is $-1$, the selected port sends, and all its partners receive.
If the speed is zero, no partner sends and some partner has zero
speed, since otherwise the passive rule would still apply. This
proves the zero-alternative assertion.

All moving demands remain connected by equalities. Use the search
tree and, for each passive demand, one pair to a previously labeled
receiver. The comparison equations remain valid because inactive
prices are fixed. At the endpoint the component can therefore contain
at most one unperturbed price. A blossom that falls to zero has
negative speed and must have been covered.

Finally, while $x$ stays tight the lower bound rises by
\[
             \theta\sum_{u\in\A} d_u(1-\nu_u(x))=\theta ,
\]
since $r$ is the only empty demand with nonzero speed. If there is
no finite bound, blossom speeds are nonnegative and every base row
has nonpositive gain. In particular
\begin{equation}\label{eq:ray}
 \sum_u d_u-\sum_i\max_b\sum_u d_u z_{iu}(b)=1 .
\end{equation}
This is the lower bound~\eqref{eq:bound} with zero costs and prices
$d$. A feasible solution would have cost zero, a contradiction.
\end{proof}

When a finite step has a row bound and no opening, some tight pair
at the endpoint has strictly positive gain for the old direction.
Indeed the row attaining the bound is now a minimizing row of positive
gain. Apply Lemma~\ref{lem:local}(i) in the new visible minimum family
at $x_i$. We use this observation both for the event count and for
the arithmetic.

\section{Undoing contractions}\label{sec:lifting}

A visible word can have many witnesses. To recover the hidden bits
we process blossoms in reverse order of creation, even across trees.
The key is to describe \emph{all} possible choices at the next
blossom, given the choices already made.

\subsection{Two disjoint cycles at one factor}\label{sec:example}

Consider six demands $a,b,c,e,f,g$. Here we allow more than two
ports per demand, using one perturbation coordinate per port.
Equivalently we can express the constraints by an exactly-one factor
at each demand. Every factor in the table has the empty row at zero
cost. Its other rows and costs are
\[
\begin{array}{c|ccc|c|cc}
 \text{factor}&P_{ab}&P_{bc}&P_{ac}&F&G&H\\\hline
 \text{rows}&ab&bc&ac&ae,\ bf,\ abef&ef&fg\\
 \text{costs}&-3&3&4&3,\ 2,\ 5&0&-4
\end{array}
\]
Factor $F$ is the product of two independent pair choices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.09cm,y=1cm,
 dem/.style={circle,draw=ink,line width=.75pt,fill=white,inner sep=.3pt,
             minimum size=6.8mm,font=\small},
 fac/.style={rectangle,draw=black!75,fill=white,minimum height=6.6mm,
             minimum width=7mm,inner sep=2pt,font=\small},
 chosen/.style={ink,line width=1.65pt}, idle/.style={black!55,line width=.68pt}]
 \node[dem] (c) at (0,0) {$c$};
 \node[dem] (a) at (2.8,1) {$a$};
 \node[dem] (b) at (2.8,-1) {$b$};
 \node[fac] (ac) at (1.25,.62) {$P_{ac}$};
 \node[fac] (bc) at (1.25,-.62) {$P_{bc}$};
 \node[fac] (ab) at (2.8,0) {$P_{ab}$};
 \node[fac] (F) at (4.8,0) {$F$};
 \node[dem] (e) at (6.8,1) {$e$};
 \node[dem] (f) at (6.8,-1) {$f$};
 \node[fac] (G) at (8,0) {$G$};
 \node[fac] (H) at (8.95,-1) {$H$};
 \node[dem] (g) at (10.4,-1) {$g$};
 \begin{scope}[on background layer]
   \node[fit=(c)(a)(b)(ab),draw=teal,dashed,fill=teal!4,
         inner sep=4.5pt,rounded corners=5pt] (boxa) {};
   \node[fit=(e)(f)(G),draw=rust,dashed,fill=rust!4,
         inner sep=4.5pt,rounded corners=5pt] (boxb) {};
 \end{scope}
 \draw[idle] (c)--(ac) (ac)--(a) (a)--(ab) (ab)--(b)
              (b)--(F) (F)--(f) (e)--(G) (G)--(f);
 \draw[chosen] (c)--(bc) (bc)--(b) (a)--(F) (F)--(e) (f)--(H) (H)--(g);
 \node[above,text=teal,font=\small] at (boxa.north) {$A=\{a,b,c\}$};
 \node[above,text=rust,font=\small] at (boxb.north) {$B=\{e,f\}$};
\end{tikzpicture}
\caption{Disjoint sets of demands interact through $F$. Circles denote
demands and squares denote factors. The thick incidences give the
lifted optimum. The cycle on $e,f$ uses pairs at $F$ and $G$.}
\label{fig:disjoint}
\end{figure}

Take roots in the stated order and order perturbations by factor,
then by demand. Each leaf price starts at $-7$. The first augmentation
uses $ab$. The search from $c$ contracts $A=\{a,b,c\}$ with reference
$ab$ at $P_{ab}$ and zero elsewhere. The table gives primary prices.
\[
\begin{array}{l@{\qquad}rrrrrr@{\qquad}rr}
 \toprule
 \text{event}&a&b&c&e&f&g&A&B\\ \midrule
 \text{cover }a,b&4&-7&-7&-7&-7&-7& &\\
 \text{form }A&-1&-2&5&-7&-7&-7&0&\\
 \text{cover }A,f&-1&-2&5&-7&-7&-7&11&\\
 \text{form }B&-1&-2&5&0&0&-7&4&0\\
 \text{cover }B,g&-1&-2&5&0&0&-7&7&3\\
 \bottomrule
\end{array}
\]

At price eleven for $A$, both $bf$ and $ae$ at $F$ tie the empty
row in primary cost. The perturbation makes $bf$ tight first, covering
$A,f$. In the search from $e$, a step of primary length zero brings
in $ae$ too. Exchanging $bf$ for $ae$ changes just $f,e$ in the
visible word. Thus $d_e=d_f=1$. At $F$ the only way to deselect $A$
is to toggle $A,f$. The passive rule gives $d_A=-1$, keeping this
option tight. When $p_A$ reaches four, $F$ and $G$ both offer a pair
on $e,f$. We contract this two-edge cycle to $B$ with reference $f$
at $F$ and zero at $G$, then cover $B,g$ by $fg$ at $H$.

At $F$ the visible bits are $a\xor b$ and $1\xor e\xor f$.
Both $ae$ and $bf$ witness $(1,0)$. Which port serves $A$?
Resolve $B$ first. Since $H$ serves $f$, $G$ must be empty and
$F$ must serve $e$. This forces $ae$ and leaves $b,c$ for $P_{bc}$.
The cost is $3-4+3=2$, equal to the sum of prices $5$ plus the sum
of minimum reduced costs $-3$.

\subsection{Reading the choices from one row}\label{sec:stars}

Fix a factor $i$ and suppress its index. At a blossom $B$ write
$t_B=h_B\dd a_B$. From $t_B$ delete every complete recorded pair
of $B$ that it contains. Call the remaining set the \emph{residue}.
For example, on a recorded pair $uv$ the patterns $00,11$ both
leave nothing, while $10,01$ leave $u,v$ respectively. Every changed
port outside the pairs remains.

\begin{lemma}[Fixed residue]\label{lem:rigid}
Assume the comparison equations. Two witnesses of the same visible
word that agree on child vectors at all blossoms newer than $B$
have the same residue at $B$.
\end{lemma}
\begin{proof}
Order the comparison equations and frozen columns by creation time.
Their matrix is block lower triangular by Invariant~\ref{inv:records}
and nonsingular by Lemma~\ref{lem:rank}. The equation comparing our
two witnesses vanishes on the active and newer columns. Its coefficient
row is therefore a linear combination of comparison rows through $B$.
By~\eqref{eq:matrix} the same combination expresses the base port
difference. Only rows of factor $i$ can occur, since the base
differences are independent and factors have disjoint ports.

On the child columns of $B$ only comparisons of $B$ itself contribute.
At $i$ each such column represents a single bit. In the coordinates
$t_B$, a comparison changes its pair by $(1,1)$ and is zero elsewhere.
Thus $t_B(u)-t_B(v)$ is fixed on each pair $uv$, as are all bits
outside the pairs. These data specify the residue.
\end{proof}

The second ingredient ensures that all choices compatible with this
residue really occur. Recall the centers $\K_B$ in~\eqref{eq:cube}
and the star $|h_B\dd k_B|=z_B$.

\begin{invariant}[Simultaneous witnesses]\label{inv:universal}
At a positive state, choose any one center $k_B\in\K_B$ at each
blossom incident to the factor. Every visible tight word has a
witness satisfying all the chosen stars.
\end{invariant}

Different choices can use different witnesses. We prove the invariant
below. No enumeration of systems of centers is needed.

\begin{lemma}[Choices at one blossom]\label{lem:fixed}
Assume the invariants at a positive state. Fix a visible tight word
and any jointly attainable child vectors at all blossoms newer than
$B$. In the remaining witnesses the residue $D$ at $B$ has size
$z_B$. The possible child vectors are exactly
\begin{equation}\label{eq:choices}
   a_B\dd D\dd\bigcup_{e\in J}e,\qquad
   J\subseteq\{e\in\mathcal P_B:e\cap D=\varnothing\}.
\end{equation}
\end{lemma}
\begin{proof}
Process the blossoms newest first. Inductively the conditions already
fixed are equivalent, among the witnesses, to one star per processed
blossom. At $B$ the bit $z_B$ is visible or fixed by its parent.
The residue is fixed by Lemma~\ref{lem:rigid}. Impose the star with
center $a_B$ as a trial. Invariant~\ref{inv:universal} supplies a
witness with exactly $z_B$ changes, so $|D|=z_B$.

All remaining changes must be complete pairs disjoint from $D$.
Conversely, for any $J$ in~\eqref{eq:choices} impose the star with
center $a_B\dd\bigcup_{e\in J}e$. A witness exists. Its changes
from this center must include $D$, which uses the entire allowance
$z_B$. Hence the star is equivalent to fixing the indicated vector.
This proves both the formula and the induction step.
\end{proof}

\subsection{One traversal of the cycle}\label{sec:liftprocedure}

\begin{proposition}[Lifting]\label{prop:lift}
Assume the invariants at a positive state. A tight assignment
covering every active demand once lifts to witnessing base rows
covering every node once.
To open just one active blossom $B$ it suffices that $B$ is covered
once. We can cover its children once and preserve all other active
bits, regardless of the other occupancies.
\end{proposition}
\begin{proof}
For a full lift keep, at each factor, the witnesses agreeing with
all choices so far. Process blossoms newest first. At the next $B$,
exactly one factor selects $B$ since any parent is already processed.
Read the residue at each factor from \emph{any} remaining witness.
By Lemma~\ref{lem:fixed} there is just one residual port in total.

List the $2k$ cycle ports of $B$ in cyclic order for $k=|\ch(B)|$.
Links alternate between recorded pairs at factors and the two cycle
ports at each child. Normally a factor link keeps its reference xor
and a child link requires xor one. The residual port fixes exactly
one link (Figure~\ref{fig:links}).
\begin{itemize}
\item On a recorded pair, it fixes both bits to the reference with
that port toggled. This reverses the factor link's xor.
\item Off the cycle, it covers its child. Fix both cycle ports at
this child to zero, reversing the child link's xor.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  bit/.style={circle,draw=ink,fill=white,inner sep=.25pt,
              minimum size=5.1mm,font=\small},
  fixed/.style={bit,draw=rust,line width=1.35pt,fill=rust!7},
  child/.style={black!75,densely dashed,line width=.8pt},
  pair/.style={teal,line width=1.15pt},
  lab/.style={font=\small,inner sep=2pt}]
 \foreach \x/\panel in {0/1,5/2,10/3}{
  \begin{scope}[xshift=\x cm]
   \ifcase\panel\or
     \def\values{{0,0,1,0,0,1}}
     \def\titletext{Reference}
   \or
     \def\values{{1,0,0,1,1,0}}
     \def\titletext{Fixed factor link}
   \or
     \def\values{{1,0,1,0,0,0}}
     \def\titletext{Fixed child link}
   \fi
   \foreach \j in {1,...,6}{
     \pgfmathtruncatemacro{\digit}{\values[\j-1]}
     \pgfmathtruncatemacro{\pin}{(\panel==2 && (\j==2 || \j==3)) ||
                                (\panel==3 && (\j==5 || \j==6))}
     \ifnum\pin=1
       \node[fixed] (p\j) at ({180-60*\j}:1.15cm) {$\digit$};
     \else
       \node[bit] (p\j) at ({180-60*\j}:1.15cm) {$\digit$};
     \fi
   }
   \draw[child] (p1)--node[lab,above] {$u$} (p2)
                (p3)--node[lab,below right] {$v$} (p4)
                (p5)--node[lab,below left] {$w$} (p6);
   \draw[pair] (p2)--(p3) (p4)--(p5) (p6)--(p1);
   \node[lab] at (0,-1.69) {\titletext};
  \end{scope}
 }
\end{tikzpicture}
\caption{Lifting a cycle on three children. Circles are ports. Solid
links join pairs at factors and dashed links join the two ports at
each child. In the middle, a factor changes the xor on its pair from
one to zero. On the right, a noncycle port covers $w$. In either case
the two heavily outlined bits determine the remaining four.}
\label{fig:links}
\end{figure}

Starting at the fixed link, propagate the other xors around the
cycle. The last bit agrees because the reference factor xors sum
to $k-1$ modulo two by~\eqref{eq:odd}, the normal child xors sum to
$k$, and exactly one xor reversed. By~\eqref{eq:choices} each factor
can realize its prescribed vector. Filter its witnesses accordingly
and continue. After processing the forest the leaf bits give the
required rows.

For a single opening, first fix arbitrary attainable choices at every
newer blossom, even in other trees. One witness per factor supplies
all of them. Use the same traversal at $B$ and keep just the newly
visible bits. The choices at the newer blossoms need never be stored.
\end{proof}

\FloatBarrier
\subsection{Why simultaneous choices exist}\label{sec:availability}

Work at one factor and impose stars at any subset of its blossoms.
A minimum in this subsection minimizes the reduced cost subject to
these restrictions. Consider a path from an active blossom $A$ down
to a blossom $B$, possibly $A=B$. Call the path \emph{free} if none
of its nodes has an imposed star and \emph{zero} in a row if all its
bits $z_C$ are zero, including both ends.

Expose a free path all at once. Perform the projections off the path
and omit its charges $-p_Cz_C$. Lemma~\ref{lem:projection} gives a
valuation $F$ on the other active ports (the \emph{exterior}) and
the ports exposed under $A$ (the \emph{interior}). The interior
consists of the side branches along the path and the children of $B$.
For each path node $C$ write $I_C$ for the interior ports below it.
By~\eqref{eq:view} we minimize
\[
   F(y)-\sum_{C\text{ on the path}}p_Cz_C(y),\qquad
   z_C(y)=\alpha_C\xor\bigoplus_{u\in I_C}y_u
\]
for fixed bits $\alpha_C$. The visible word is the exterior together
with $z_A$.

\Needspace{19\baselineskip}
\begin{lemma}[Adding a star]\label{lem:add}
Let the path prices be positive and let $b$ be a minimum with the
path zero. Every minimizing visible word has a minimum representative
differing from $b$ on at most one interior port. In particular the
star with center $h_B(b)$ at $B$ preserves every such word.
\end{lemma}
\begin{proof}
Fix a minimum $y$. Among minima with the same interior as $b$, choose
$x$ agreeing with $y$ on as many exterior ports as possible. If the
exteriors agree, $x$ already works since the visible words have
constant parity.

Otherwise exchange in $F$ between $x$ and $y$ at a differing exterior
port. Both resulting rows $x',y'$ are still minima. Indeed each
path bit flips in both rows or neither. Since it starts at zero in
$x$, its sum over the two rows cannot decrease. Hence the sum of
the charged costs cannot increase. In particular a path bit that is zero
in both rows cannot flip, by strict positivity of its price.

The partner must be interior, since an exterior partner would improve
agreement by two. Thus $z_A$ flips in both rows. Necessarily
$z_A(y)=z_A(x')=1$ and $z_A(y')=0$.

If a second exterior disagreement remained, exchange at it between
the \emph{original} $x$ and $y'$. Both now have $z_A=0$, so the
partner must be exterior. Both changes would bring $x$ closer to
$y$, since every exterior disagreement with $y'$ is also one with
$y$. This contradicts the choice of $x$.

Thus $x'$ has the visible word of $y$ and differs from $b$ on just
one interior port. In either case at most one child bit of $B$ has
changed, which gives the star by parity.
\end{proof}

There are two orders of interest. In the lift we fix newer choices
first to determine the residue. In the following proof we impose
older stars first to keep the path to the next blossom free.

\begin{lemma}[Zero test]\label{lem:test}
At positive prices, the zero alternatives of Invariant~\ref{inv:zero}
and the simultaneous witnesses of Invariant~\ref{inv:universal}
together are equivalent to this test at every factor. For each
incident active blossom $A$ and each choice of all centers, some
unrestricted minimum row satisfies the chosen stars and has $z_A=0$.
\end{lemma}
\begin{proof}
The forward direction is immediate. The test gives zero alternatives.
To realize any prescribed tight word, add the desired stars
\emph{oldest first}. When adding the star at $B$ the entire path
from its active ancestor $A$ is still free.

Extend the stars already chosen by the prescribed center at $B$.
At each strict ancestor choose a center whose bit toward $B$ is zero.
This is possible since noncycle ports are zero in the reference and
a cycle port can be toggled by its pair. Complete the other choices
arbitrarily. The row supplied by the test has $z_A=0$. Each star
along the path therefore forces its center, successively giving a
zero path and the desired child vector at $B$. Discard the temporary
restrictions. This row meets the hypotheses of Lemma~\ref{lem:add}
for the previously imposed stars. Adding the star at $B$ thus
preserves the desired visible word.
\end{proof}

\subsection{Preserving the invariants}\label{sec:maintenance}

Initially there are no blossoms. An augmentation leaves all minimizing
families and comparison equations unchanged. A contraction preserves
the equations and zero alternatives, and forces a price step before
any other operation (Lemmas~\ref{lem:cycle} and~\ref{lem:newborn}).
It remains to check a finite price step, possibly starting with a
new blossom and ending with an opening.

\lead{Inside the step.}
The slack of each base row is affine and nonnegative throughout the
step. The interior minima are exactly the initial minima of gain zero.
They remain minima at the endpoint. All witnesses of one visible
word have the same gain.

Thus every interior tight word retains witnesses satisfying any
prescribed stars at the older blossoms. Even if a blossom $B$ was
just formed, take an interior witness and consider its visible word
immediately before contraction. All witnesses of that old word
project to the same new word and survive together.

To add a star at the new $B$ we use the reference $\bar x$.
Its projection survives. Indeed, it equals $x$ if $B=r$, and otherwise
its total gain relative to $x$ is $d_r-d_B=0$ by
Lemma~\ref{lem:newborn}. Each factor's gain is nonpositive, hence zero.
All the variants in~\eqref{eq:cube} have the same projection as the
reference. Each therefore has a surviving representative satisfying
the prescribed older stars, with $z_B=0$ and its prescribed center
at $B$. Apply Lemma~\ref{lem:add} to the single node $B$, now of
positive price. This proves simultaneous witnesses. Zero alternatives
hold by Lemma~\ref{lem:move}.

\lead{At the endpoint.}
The interior zero test uses only surviving rows. If no blossom opens,
the same test holds at the endpoint. Lemma~\ref{lem:test} therefore
covers even the newly tight words.

If $B$ opens, expose it by Proposition~\ref{prop:lift} in the interior.
All witnesses of the maintained words survive from the start, and
deleting the zero charge at the endpoint changes no costs. The
children are covered and the remaining blossom prices are positive.
For the zero test at a surviving active blossom, extend any proposed
system by any center at $B$ and use the interior test. For a newly
exposed blossom $D\in\ch(B)$, choose a center at $B$ with coordinate
zero at $D$ and apply the interior test with $z_B=0$. Its row has
$z_D=0$. Thus the test holds in the new forest as well.

\lead{Restoring the comparison equations.}
Only an opening needs attention. The old comparisons for a newer
cycle might differ on the newly exposed children of $B$. To replace
them, take any remaining blossom $D$ and pair $e$ at a factor $i$.
Choose a new tight word with zero at the active ancestor of $D$,
possibly $D$ itself. As in the zero test, choose centers forcing the
path down to $D$ to be zero. Use simultaneous witnesses for this
same word with two systems differing only at $D$, where the centers
are $a_{iD}$ and $a_{iD}\dd e$. These are the required child vectors.

These two witnesses are also minima just before deleting $B$, since
$p_B=0$. They agree on the old visible word. Compare their child
vectors in reverse creation order down to, but excluding, $D$.
At $B$ itself they agree by exposure. At every other such blossom
they have the same residue by Lemma~\ref{lem:rigid} with the old
equations, and satisfy the same star. Thus they agree there too.
Indeed, for output zero the center fixes the vector. For output one
the residue fixes the exceptional port or pair, and all other bits
equal the center. This argument uses no positivity. We have proved
Invariant~\ref{inv:records} for the new forest.

This completes the induction. In particular a target stays a leaf
at its initial price until augmentation. Only the search root can
be contracted while empty, and every opening restores covered children.

\section{Progress and termination}\label{sec:complexity}

A step may have primary length zero. To count steps we track which
changes of occupancy are possible, even when the search tree is
rebuilt.

\subsection{Which labels persist?}\label{sec:reach}

In a phase, a covered demand $u$ is \emph{reachable with sign}
$s\in\{+1,-1\}$ if some tight assignment $y$ satisfies
\begin{equation}\label{eq:reach}
                   \nu(y)-\nu(x)=\mathbf e_r-s\mathbf e_u .
\end{equation}
Thus we can cover the root at the price of leaving $u$ empty or
selecting it twice. Also include $r$ with sign $+1$. A \emph{price
decision} is the point after the passive rule and before
testing~\eqref{eq:step}.

\begin{lemma}\label{lem:reach}
At a price decision the reachable signed demands are exactly the search
labels, excluding passive labels. These signs survive a finite price
step. At an opening they survive outside the blossom opened.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:paths} realizes every search label. Conversely, use
just the search labels, with zero elsewhere. By~\eqref{eq:dir}
the total gain of any tight assignment over $x$ is nonpositive.
In~\eqref{eq:reach} it is $1-sd_u$, forcing $d_u=s$.

When the passive labels are added, this gain is still zero, since
only $r$ and $u$ have changed occupancies. Each factor's gain is
nonpositive, hence zero. The witness therefore stays tight. If $B$
opens and $u\ne B$, the witness still covers $B$ once. Expose that
blossom in the witness by Proposition~\ref{prop:lift} at an interior
point of the step. The resulting rows survive the opening and cover
each exposed child once, as in the maintained assignment.
\end{proof}

\begin{lemma}[Reachability through a contraction]\label{lem:through}
On contracting $S$ to $B$, every reachable sign outside $S$ survives,
using the image of the root. The new $B$ is reachable with sign $+1$.
\end{lemma}
\begin{proof}
If $B$ is not the root, the projected reference witnesses its positive
sign by Lemma~\ref{lem:cycle}. The root is included by definition.

Take a covered $u\notin S$ and a witness $y$ of~\eqref{eq:reach}.
Compare the projections of $y$ and the \emph{reference} $\bar x$
at the instant of contraction. Both are tight. The reference has no
selection at $B$. Outside $B$ the two projected occupancies differ
only at $u$, by one. In particular, if the root lies outside $S$,
both cover it.

Let $D$ be the set of demands where the projected words have changed
ports, and let $h$ count those changes at $B$. The total number of
changes is even by local parity, and the number at $u$ is odd.
Hence $h$ is odd and $B\in D$. At every demand in
$D\setminus\{B,u\}$ there are at least two changes. Since $p_B=0$,
\eqref{eq:capacity} gives
\[
  h+1+2(|D|-2)\ \le\ \#\{\text{changed ports}\}\ \le\ 2(|D|-1).
\]
Thus $h=1$. The projection of $y$ covers $B$ exactly once, as required
both when $B$ becomes the root and when it is a covered demand.
\end{proof}

\begin{corollary}\label{cor:old}
Only blossoms already present at the start of a phase can open during
that phase.
\end{corollary}
\begin{proof}
Suppose $B$ is the first blossom created and then opened within the
phase, ordered by opening time. It must have been active continuously
since its creation. If it had become a child, its newer parent would
already have opened. By Lemmas~\ref{lem:reach} and~\ref{lem:through},
$B$ retains its positive reachable sign at every price decision since
creation, so its price cannot decrease.
\end{proof}

\subsection{Counting price decisions}\label{sec:events}

An \emph{interval} is a maximal run of price decisions in one phase
with no intervening forest change and with the same search labels.
The maintained assignment is constant in an interval.

\begin{lemma}\label{lem:count}
For $n>0$ each phase has at most $4n$ intervals and fewer than $2n$
forest changes. Within an interval the passive set strictly shrinks
between decisions. Thus there are $O((n+1)^2)$ intervals in total
and $O((n+1)^3)$ price decisions.
\end{lemma}
\begin{proof}
\emph{Count nodes.} A forest with $n$ leaves has fewer than $n$
blossoms. Only old blossoms can open in the phase
(Corollary~\ref{cor:old}). Hence fewer than $n$ open and fewer than
$n$ are created, since all new ones survive. Including leaves, fewer
than $3n$ different nodes occur. Each is active for at most one
stretch of the phase. Once it becomes a child of a new blossom,
it stays hidden.

\emph{Count first labels.} By the reachability lemmas, once a node
has a search label at a price decision, it keeps that sign at every
subsequent decision while active. Charge the first interval to its
root. Charge a later interval to an intervening opening if there
was one. Otherwise, after a contraction the new blossom has its first
label by Lemma~\ref{lem:newborn}. With no forest change the search
labels must have grown. In either case charge a node receiving its
first search label at a decision. No node is charged twice for a
first label, so fewer than $3n+n$ intervals occur.

\emph{Count lost passive labels.} Consider consecutive decisions in
an interval. Each previously unlabeled covered blossom had a tight
pair from its selected port to another unlabeled demand. Indeed no
partner could send, and if all received the passive rule would have
applied. Both speeds were zero, so this pair stays tight. None of
these blossoms can be the first to acquire a new passive label.

Some newly tight pair has positive gain for the old direction by
Lemma~\ref{lem:move} and the observation following it. Thus the old
direction now violates~\eqref{eq:dir}, so at least one passive label
is lost. There are at most $n$ decisions per interval, including a
possible final unbounded one, since the root always moves. Each
augmentation removes two empties. This bounds the number of phases
by $1+\lfloor n/2\rfloor$.
\end{proof}

\subsection{Correctness and bit complexity}\label{sec:basiccost}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The counts apply to every finite prefix. Each iteration augments,
contracts or makes a price decision, so the algorithm terminates.
An unbounded step gives the infeasibility certificate~\eqref{eq:ray}.
Otherwise all active demands are covered on termination. All blossom
prices are positive, since a contraction preserves the number of
empties and an opening is immediate. Proposition~\ref{prop:lift}
now gives rows attaining the lower bound~\eqref{eq:bound}. Take
primary coordinates and undo normalization to obtain an optimum.

For the operation count put $N=1+m+\sum_i|\F_i|$. There are $O(N)$
base rows and $O(m+1)$ nodes. Store each row's current bits and reduced
cost vector. Each contraction adds a bit and each opening deletes one
at price zero. A price step subtracts
$\theta\sum_{u\in\A}d_uz_{iu}(b)$ from $c_i(b)$. Thus scanning all
rows for minima, tight pairs, bounds and updates costs $O((m+1)N)$
scalar operations per iteration. Keep duplicate pairs if necessary.
Even a fresh scan for each passive label fits this bound. For lifting,
filter the rows by the chosen child vectors, newest first. The sum of
the child counts is the number of forest edges, at most $2n$, so a
whole lift also fits the bound. The literal vector implementation
takes $O((m+1)^4N)$ operations.

For bit lengths start with a common denominator equal to the product
of input denominators. A step divides only by a positive integer gain
at most $n$, so the common denominator grows by a factor at most
$\max(1,n)$ per step. If all prices and base costs have coordinates
of absolute value at most $H\ge1$, each reduced cost coordinate is
at most $(1+2n)H$ in absolute value. Thus a step multiplies the bound
on prices by at most $3+4n$. Both estimates give polynomial bit
lengths, also for the cross products used to compare bounds. This
proves strong polynomiality.
\end{proof}

\iffullpaper

\section{Faster implementations}\label{sec:implementation}

We now improve the operation count without changing the search.
Let $N=1+m+\sum_i|\F_i|$ and
$S=1+m+\sum_i(1+|P_i|)|\F_i|$. We first encode each price by two
integers. This gives an $O((m+1)^3N)$ implementation. A priority
queue then avoids rescanning all rows when only passive labels change.

The two improvements address different costs. Half-integrality and
a bound on the size of the perturbations justify the encoding. The
queue uses only the interval structure in Lemma~\ref{lem:count}.
Appendix~\ref{app:sharp} shows why repeated losses of passive labels
matter, even with bounded arity.

\subsection{Half-integrality}\label{sec:half}

\begin{lemma}\label{lem:half}
If the input costs are integral, then every coordinate of every price
at a discrete state of the algorithm belongs to $\tfrac12\Z$.
\end{lemma}
\begin{proof}
The initial prices are integral. Given half-integral price vectors,
color each leaf $v$ by
\[
           \chi_v=\sum_{u\ \text{on the path from }v
                          \text{ to its active ancestor}} 2p_u
                 \pmod 2 \quad\text{in }\Ftwo^{\,1+2n},
\]
including both ends of the path. We maintain that all leaves under
an active $u$ have the same color $\chi_u$. This is initially true.
For any two base rows at one factor,~\eqref{eq:reduced} gives
\begin{equation}\label{eq:color}
              2\Delta c_i\equiv
                  \sum_{u\in\A}\chi_u\,\Delta z_{iu}\pmod 2 .
\end{equation}
Indeed, twice the input cost vector vanishes modulo two. In each
bit difference the reference cancels, leaving the sum of the base
port changes below the node. Collect terms by leaf and then by
active demand. In particular the ends of every tight pair have the
same color, by comparing their witnesses. Hence the children joined
by a contraction have a common color. Contraction and opening at
price zero preserve the assertion.

Consider a finite price step. If a price falls to zero the step is
already half-integral. Otherwise take a newly tight pair of positive
gain as after Lemma~\ref{lem:move}. Its gain is one or two. Compare
an old witness of $x_i$ with a base row realizing the new pair at
the endpoint. The old slack divided by the gain is the step length.
For gain one the slack is half-integral. For gain two both ends move,
and all moving demands are connected by old tight pairs, including
the pairs attaching passive labels. Their colors agree. Thus
\eqref{eq:color} makes the old slack integral, so division by two
again gives a half-integral vector. The update shifts leaf colors
uniformly below each active demand, completing the induction.
\end{proof}

\subsection{Vacancies and double selections}\label{sec:defects}

We need a bound on prices frozen at contractions. To obtain it we
compare the costs of tight assignments with one defect in different
positions. The following variant of the lifting procedure lets us
follow a defect all the way down to a leaf.

\begin{lemma}[Lifting a defect]\label{lem:defect}
At a positive state let a tight assignment have occupancies
in $\{0,1,2\}$. Call a node with occupancy zero or two \emph{defective}.
There is a lift in which the defects below each defective active
demand form a single path from that demand to a leaf. Along the path
the occupancies are a string of twos followed by a string of zeros,
either string possibly empty. From any vacancy one may prescribe the
rest of its path. All other nodes have occupancy one.
\end{lemma}
\begin{proof}
Use the same reverse order as in Proposition~\ref{prop:lift}.
It suffices to pass a single defect from a blossom $B$ to a child.
For occupancy zero all factor links are free to take either state
with their reference xor. Prescribe $00$ at any child link. All other
child links can have xor one, by the parity check in the proposition.
The same holds if we prescribe $11$ instead.

Now suppose two factors select $B$. Each has one residual port by
Lemma~\ref{lem:fixed}.
If two noncycle ports serve the same child, prescribe $00$ there
as above. This child has occupancy two.

Otherwise the two residual ports mark distinct links. A residual port
on a recorded pair fixes that pair with the reverse of its reference
xor. A noncycle selection marks a child link, provisionally
fixing its two bits to $00$. Unmarked factor links keep their reference
xor and unmarked child links require xor one. These requirements
have inconsistent total xor, since the two marks make two reversals
in a system whose total xor was one.

Cut at the marked links. Each of the two remaining paths has specified
endpoint bits, and exactly one path is inconsistent. A path may have
length zero, in which case its endpoint specifications concern the
same bit. If the inconsistent path contains a child link, reverse the
xor on one such link. This leaves its child empty or doubly covered.
Otherwise at least one of the two marks is a child link, since factor
links alternate with child links. Change its endpoint on that path
from zero to one. The marked child is then doubly covered. In each
case all remaining bits are obtained by propagation, and the formula~\eqref{eq:choices}
realizes them as before. After a defect becomes a vacancy, always
pass on a vacancy.
\end{proof}

\subsection{Encoding the perturbation}\label{sec:encoding}

A direct implementation uses $1+2n$ rational numbers for each price.
We now encode all secondary coordinates by one $O(n\log(n+2))$-bit
integer. The main point is to bound the prices frozen in a blossom.
We compare two ways to place a defect in the cycle just before its
contraction.

\begin{lemma}\label{lem:magnitude}
Fix one coordinate. Let $H\ge1$ bound the absolute values of the
initial prices and perturbed base costs in this coordinate, and the
sum over factors of the ranges of these costs. Put
\[
 I=3n+1,\qquad C=1+2nI,\qquad P=I+RnC,\qquad M=1+2nP ,
\]
where $R=(n+1)^2(6n+1)$ is a convenient upper bound on the number
of decisions by Lemma~\ref{lem:count}. At every discrete state,
the absolute values in this coordinate are bounded by $PH$ for
prices and by $MH$ for reduced costs.
\end{lemma}
\begin{proof}
\emph{Frozen prices.}
For a node $B$ of height $h(B)$ and a leaf $a$ below it let $\psi_B(a)$
be the sum of prices on the path from $a$ up to but excluding $B$.
Both quantities are zero when $B$ is a leaf. We claim
\begin{equation}\label{eq:pathprice}
                     |\psi_B(a)|\le \tfrac32 h(B) H .
\end{equation}
These path sums are frozen throughout the lifetime of $B$. We work
at the positive state just before its creation.

By Lemma~\ref{lem:cycle} all choices of the cycle pairs in the
reference are tight. We can leave any one child empty or doubly
covered, covering the rest once. Indeed, prescribe $00$ or $11$
at that child link and propagate the xors as in
Lemma~\ref{lem:defect}. All active occupancies outside the cycle
are fixed and at most one. Lift each resulting assignment, always
using the same vacancy paths outside the cycle.

For any $a$ we can therefore obtain a tight tuple whose only defects
in the future subtree of $B$ are vacancies on the path to $a$.
All these tuples have the same total reduced cost. Their total base
costs differ by at most $H$, so comparing occupancies gives
$|\psi_B(a)-\psi_B(b)|\le H$ for any two leaves below $B$.

Next start with a doubly covered child. By Lemma~\ref{lem:defect}
its lift gives a path to some leaf $b$ with an initial nonempty
segment of twos followed by zeros. Compare with the all-vacancy
path to this same $b$. The occupancy differences are exactly two
on the initial segment and zero elsewhere. Thus the price sum on
the initial segment has absolute value at most $H/2$. If $D$ is
the last node of that segment, this sum is $\psi_B(b)-\psi_D(b)$.
Since $h(D)<h(B)$, induction and the pairwise bound give
\eqref{eq:pathprice}. For a child $u$ of $B$ and a leaf $a$ below
$u$, we have $p_u=\psi_B(a)-\psi_u(a)$. Every inactive price is therefore
bounded by $3nH$ in absolute value.

\lead{Moving prices.}
Any tight pair at $x_i$ on active demands $u,v$ gives
an equation
\[
                 \sigma_{iu}p_u+\sigma_{iv}p_v=b,\qquad |b|\le CH
\]
in this coordinate. Compare witnesses and put all inactive terms on
the right. At the endpoint of a finite price step, all moving demands
are connected by old tight pairs of zero gain, by
Lemma~\ref{lem:move}. On each of these pairs the equation bounds the
difference between $d_up_u$ and $d_vp_v$ by $CH$ in absolute value.
Thus any two such signed prices differ by at most $(n-1)CH$.

If a moving price hits zero, this bounds every moving price.
Otherwise a new tight pair has positive gain. For gain one the pair
joins a moving demand to a stationary one, so the new maximum absolute
price is at most the old maximum plus $nCH$. For gain two the equation
bounds the \emph{sum} of the two signed prices by $CH$ in absolute
value. Since every moving signed price is within $(n-1)CH$ of each
summand, its absolute value is at most $nCH$. A forest change adds
only a zero price or deletes one. This proves the price bound, and
\eqref{eq:reduced} gives the cost bound.
\end{proof}

For the secondary coordinates we may take $H=1$. They are
half-integral even for rational input, since clearing denominators
in the primary coordinate leaves the secondary coordinates unchanged.
For a price or reduced cost $v=(v_0,\ldots,v_{2n})$ store
\begin{equation}\label{eq:encoding}
      \Bigl(2D v_0,\ \sum_{j=1}^{2n} 2v_j K^{2n-j}\Bigr),
      \qquad K=8(n+1)M+2 ,
\end{equation}
where $D$ is the product of the input denominators. Both entries
are integers. Indeed, after multiplying the primary coordinate by
$D$ the initial prices are integral and the proof of
Lemma~\ref{lem:half} applies.

All comparisons agree with lexicographic comparison of the two
stored integers. Even in the cross multiplication comparing two
ratios in~\eqref{eq:step}, each coefficient of the difference of the
second entries has absolute value at most $8(n+1)M$. This uses the
bound $n$ on the gains and the factor two in~\eqref{eq:encoding}.
The first nonzero coefficient dominates the rest by the choice of
$K$. The encoding is linear, so additions, subtractions and
multiplication by a speed or gain act directly on it. Division by
the denominator of the chosen ratio is exact in each stored entry,
since the step length is the difference between two successive
prices of the root. Induction therefore gives the same
run as the vector implementation.

\subsection{Scanning the tables}\label{sec:cost}

\begin{proposition}\label{prop:scan}
With encoding~\eqref{eq:encoding}, Algorithm~\ref{alg:main} takes
$O((m+1)^3N)$ scalar operations.
\end{proposition}
\begin{proof}
Store the current bits and encoded reduced cost at each base row.
To update its cost subtract $\theta s_i(b)$, where
$s_i(b)=\sum_{u\in\A}d_uz_{iu}(b)$. The gain in~\eqref{eq:step}
is this score minus that of a witness for $x_i$.

Whenever $x$ or the forest changes, compare each row's visible word
with $x_i$. If they differ in two positions, store the corresponding
pair with the row. This costs $O((m+1)N)$ operations. At each search
one scan finds the minima, and another collects the stored pairs of
the minimizing rows. Keeping duplicate pairs, we search the lists
in $O(N)$ time.

Use a queue for the passive rule. At each eligible blossom count the
partners of its selected port that do not yet receive. Record each
such occurrence at the partner. When a port starts receiving,
decrement its associated counts, queuing a blossom when its count
reaches zero. Each entry is processed a constant number of times.
Thus finding the direction takes $O(N)$ operations.

Compute scores from scratch initially and when $x$ or the forest
changes. Otherwise, for each changed speed at $u$, add its increment
times $z_{iu}(b)$ to every row score. In each interval of
Lemma~\ref{lem:count} at most $n$ speeds change in total, so all
score computations together cost $O((m+1)N)$ operations per interval.
With scores available, a price decision and update take $O(N)$ operations.

There are $O((m+1)^2)$ intervals and forest changes and
$O((m+1)^3)$ decisions. Each change of the forest or assignment,
including a lift, costs $O((m+1)N)$ as in Section~\ref{sec:basiccost}.
Summing gives the asserted bound. Computing $K$ and its powers
takes $O(m+1)$ operations. Since $K$ is polynomial in $n+1$, the
encoded secondary part has $O((n+1)\log(n+2))$ bits. The primary
part has polynomial bit length as before.
\end{proof}

\subsection{Scheduling the next tight pair}\label{sec:heap}

The implementation above scans the rows at each price decision.
On an interval of Lemma~\ref{lem:count}, only passive labels can
disappear. We can process the whole interval by scheduling pair
changes and updating their times locally. Algorithm~\ref{alg:queue}
summarizes the resulting replacement for steps 6--7 of
Algorithm~\ref{alg:main}.

\begin{theorem}\label{thm:fast}
Put $S=1+m+\sum_i (1+|P_i|)|\F_i|$. The operation bound in
Proposition~\ref{prop:scan} can be sharpened to
\[
             O\big((m+1)^2(S+N\log(m+2))\big).
\]
In particular, for bounded arity and no isolated factors the bound
is $O((m+1)^3\log(m+2))$.
\end{theorem}
\begin{proof}
\emph{Which bounds to keep.}
Fix the forest and $x$. For each visible word differing from $x_i$
at just two ports $u,v$, retain the slack $s$ of a cheapest base row
relative to $x_i$, whether or not this slack is zero. We call this
a candidate pair. Its gain is
$g=\sigma_{iu}d_u+\sigma_{iv}d_v$. With the current direction it
contributes a bound $s/g$ if $g>0$. Keep also the bounds for
blossoms moving down.

These bounds suffice to give the exact step, including an unbounded
one. Indeed, any finite endpoint without an opening has a tight pair
of positive gain, by the observation after Lemma~\ref{lem:move}.
The pair's cheapest representative can be chosen once for the whole
interval, since the ordering inside a visible fiber stays fixed.

\lead{When to repeat the search.}
Let $J$ be the set labeled by the search and $P$ the passive set,
initially in the order in which the passive rule added its labels.
Take a finite step. End the interval if a blossom opens. Otherwise
consider \emph{all} candidate pairs that attain the bound. These
are exactly the newly tight pairs, since a previously positive
slack reaches zero only with positive gain.

If any of these pairs sends from $J$ in the old direction, end
the interval and repeat the search. In fact, if no augmentation or
forest change intervenes, all old search labels persist with their
signs. The other end of the new pair could not already receive in
$J$ since the gain was positive. A completed search with just the
old labels would therefore be impossible.

If there is no such sender, the search labels are unchanged.
All previously processed sends from $J$ went to receivers in $J$,
so those pairs have zero gain and survive. No new send from $J$
is available. We need only compute which passive labels disappear.

\lead{Updating the passive labels.}
At the start of the interval record a dependency $B\to D$ whenever
a tight pair joins the selected port of a passive $B$ to a receiving
port of a passive $D$. Each dependency points to an earlier passive
label. As long as both labels remain, the pair stays tight.
Conversely, any such tight pair between surviving passive labels
was already tight at the start, because its gain has remained zero.

Delete from $P$ every sending end of the newly tight pairs.
Whenever $D$ is deleted, delete any remaining $B$ with $B\to D$.
This procedure gives exactly the new passive set. Indeed no new
passive label can arise, by the persistence of the zero-speed pairs
in the proof of Lemma~\ref{lem:count}. At a newly tight pair the
other end of a sender either sends itself or is stationary. It
cannot become a receiver by losing labels. Thus the original
deletions are necessary, and the dependencies force the subsequent
ones. Conversely, try the remaining labels in their original order.
Every tight partner of a remaining selected port receives in $J$
or at an earlier remaining passive label. An old receiver lost in
this step would have forced a deletion, and a newly tight pair
at this port would have done so directly. Hence the passive rule
adds every remaining label.

\Needspace{7\baselineskip}
\lead{Queue operations.}
Measure time $t$ by the cumulative price increase of the root
since the start of the interval. Each pair slack is affine,
$s=b-gt$, until an endpoint speed changes. Store $b,g$ and insert
$b/g$ in an indexed binary heap when $g>0$. Use the same rule for
the prices of blossoms moving down. When the gain changes to $g'$
at time $t$, replace $b$ by $b+(g'-g)t$ and update the heap.
Remove all earliest keys together. If no key exists, return the
current infeasibility direction.

The arithmetic of~\eqref{eq:encoding} suffices. Comparing two
absolute times is identical, after cross multiplication, to comparing
the remaining times, since the common $t$ cancels. The remaining
numerators are current slacks or prices, so the same digit bound
applies. The chosen time is a difference of two root prices and
has an exact encoding. The intercepts also have polynomial bit length
since $|g|\le2$ and $b=s+gt$.

\begin{figure}[!ht]
\hrule
\smallskip
\refstepcounter{algorithm}\label{alg:queue}
\bookmark[dest=algorithm.2,level=3]{Algorithm 2. Processing a price interval}
\noindent\textbf{Algorithm \thealgorithm}\quad Processing a price interval
\smallskip\hrule
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em,itemsep=3pt]
\item Apply the passive rule. Record the dependencies, initialize
the heap of pair and blossom bounds, and set $t=0$.
\item If the heap is empty, certify infeasibility with the current
direction. Otherwise advance $t$ to its minimum and extract all ties.
\item If a blossom price hit zero, apply the accumulated price
changes, open the blossom and restart the search.
\item If any extracted pair sends from a search label, apply the
accumulated changes and restart the search.
\item Stop the sending passive labels of the extracted pairs,
propagate all forced stops, update the affected keys and go to step 2.
\end{enumerate}
\hrule
\end{figure}

Each speed changes at most once in an interval. Keep lists of incident
pairs, updating a pair only when an endpoint loses its label. Each
key is inserted, changed or removed a constant number of times.
Each dependency is inspected at most once in propagating deletions.
There are $O(N)$ candidate pairs and at most $O((m+1)^2)$, since
a factor has at most its base arity in visible ports and the sum of
the base arities is $2n$. Grouping rows by their two differing
ports in a balanced tree per factor and performing all heap operations
therefore cost $O(S+N\log(m+2))$ per interval, including the initial
row scan. Record the time at which each moving demand stops. At
the end of the interval update all prices and all reduced costs in
$O(S)$ operations from the total movements. The normalization adds
only $O(m)$ to the size measured by $S$.

\lead{Time for lifting.}
At contraction store each factor's incident children and the current
bit of each of its rows at those children. At a single opening we need
just one witness at each factor to read off the residues. By
Proposition~\ref{prop:lift} the resulting traversal directly specifies
the new visible words. Restore the stored columns and discard the
opened column. Each change thus takes $O(S)$ time since a row at
factor $i$ has at most $|P_i|$ incident active ports, including the
children just exposed. The single final lift may use the basic
$O((m+1)N)$ implementation.

All other structural operations and the initial search of each
interval take $O(S+N\log(m+2))$ time or less. Apply
Lemma~\ref{lem:count} to finish the proof.
\end{proof}

\section{Parity inequalities and certificates}\label{sec:certificates}

We now translate the lower bound and the infeasibility certificate
to the input graph. The resulting certificates can be checked without
running the algorithm. Order the ends of each edge arbitrarily. In a tuple
$R=(r_i)_{i\in V}\in\prod_i\F_i$ of independently chosen rows, write
$a_e,b_e$ for the bits at its first and second ends. Charge $w_e$ to the
first end, so the cost of the tuple is
\[
             C(R)=\sum_e w_e a_e+\sum_i f_i(r_i).
\]
Consistency means $a_e=b_e$ for all $e$.

For $U\subseteq E$, let $\pi_i(U,r_i)$ be the parity of the selected
ports of $r_i$ on edges of $U$. Both ports of a loop count. For
$\alpha\in\{0,1\}^V$ of odd weight put
\begin{equation}\label{eq:payoff}
 D_{U,\alpha}(R)=1-\sum_{i\in V}\ind{\pi_i(U,r_i)\ne\alpha_i}.
\end{equation}
In a consistent tuple the parity vector has even weight, since each
selected edge in $U$ contributes twice. Thus the \emph{parity inequality}
$D_{U,\alpha}(R)\le 0$ holds. More generally, a positive value in
\eqref{eq:payoff} must equal one and requires a disagreement in $U$.

Given free prices $\gamma\in\Q^E$ and nonnegative prices $q_j$ for
pairs $(U_j,\alpha^j)$, define
\begin{equation}\label{eq:dual}
 L_G(\gamma,q)=\min_{R\in\prod_i\F_i}
 \left(C(R)-\sum_e\gamma_e(a_e-b_e)+
                   \sum_j q_j D_{U_j,\alpha^j}(R)\right).
\end{equation}
This is a lower bound on $\Opt$. It takes one minimum per table to
evaluate it. A family of sets is \emph{laminar} if any two are
disjoint or one contains the other.

\Needspace{10\baselineskip}
\begin{theorem}[Parity certificates]\label{thm:cert}
For a feasible instance, $\Opt=\max_{\gamma,q}L_G(\gamma,q)$.
There is an attaining family of $O(m)$ nonempty, distinct, laminar
edge sets. If all costs are integers, all prices may be taken in
$\tfrac12\Z$.

For an infeasible instance with nonempty tables, let $\rho$ be the
common parity of $\sum_i|r_i|$ over all row tuples. There is a
partition of $E$ into nonempty sets $U_j$ and a choice of odd
vectors $\alpha^j$ such that
\begin{equation}\label{eq:disjoint}
          \min_{R\in\prod_i\F_i}\sum_j D_{U_j,\alpha^j}(R)\ \ge\ 2-\rho .
\end{equation}
The algorithm constructs the respective certificates in strongly
polynomial time.
\end{theorem}

We prove the theorem in Section~\ref{sec:transfer}. The signs and the
restriction to a product of local tables in~\eqref{eq:dual} are important.
An independent tuple may violate many edge equations. All its terms can
still be evaluated locally. Checking a supplied certificate requires no
exchange axiom.

\subsection{An exact relaxation for the edge marginals}

Give factor $i$ a distribution $\lambda_i$ on $\F_i$. Require the two
one-port marginals of each edge to agree, with common mean $x_e$.
In addition impose
\begin{equation}\label{eq:lp}
 \sum_{i\in V}\Pr_{r_i\sim\lambda_i}
        \{\pi_i(U,r_i)\ne\alpha_i\}\ \ge\ 1
 \qquad(U\subseteq E,\ |\alpha|\text{ odd}).
\end{equation}
These are linear inequalities on the distributions.

\begin{corollary}\label{cor:lp}
The projection of this system onto $x$ is the convex hull of feasible
edge assignments. Moreover, minimizing
$\sum_e w_e x_e+\sum_i\E_{\lambda_i} f_i(r_i)$ over the system gives
$\Opt$ for every choice of valuations in~\eqref{eq:opt}.
\end{corollary}
\begin{proof}
Take expectations in the expression minimized in~\eqref{eq:dual}.
The edge terms vanish and the parity terms are nonpositive. Hence
$L_G$ bounds the fractional objective from below. Apply
Theorem~\ref{thm:cert} and use point masses for the reverse inequality.
In the infeasible case~\eqref{eq:disjoint} excludes even a fractional
solution. Taking all $f_i=0$ and varying the rational vector $w$ gives
the projection claim by separation.
\end{proof}

For perfect matching, let $W$ be an odd set of vertices, take $U$ to
be the edges internal to $W$ and $\alpha$ its vertex indicator.
At a vertex of $W$ a discrepancy occurs precisely when its selected
edge leaves $W$. Thus~\eqref{eq:lp} includes Edmonds' odd cut inequality
$x(\delta(W))\ge 1$. For example, on two triangles joined by a bridge,
the one-port marginal equations alone permit a half on each triangle
edge and zero on the bridge. The inequality for either triangle forces
one on the bridge.

\begin{example}[Half-integers are necessary]\label{ex:prism}
Number each triangle of the prism in Figure~\ref{fig:prism} from one
to three, with the vertical edges joining like numbers. Give the
vertical edge at vertex one cost $1$ and edge $23$ at the top cost $-1$.
Every other edge has cost zero. Each of the three perfect matchings
using just one vertical edge has cost zero. They cover all the edges
between them. The matching of all three vertical edges has cost one.

In an attaining certificate each optimal matching minimizes the
expression in~\eqref{eq:dual}. Since it separates over the vertices,
every singleton at every vertex is a local minimizer. The fourth
matching must therefore minimize the expression too. The edge equations
vanish on it and each $D_{U,\alpha}$ is even on every consistent tuple.
Integral $q_j$ could not reduce its cost from one to zero, regardless
of the edge prices.

Conversely, price the odd cut of the top triangle at $1/2$. Order
the top edges from smaller to larger index and the vertical edges
from top to bottom. Set $\gamma_e=-1/2$ on the top edges and zero
elsewhere. Each local choice contributes $1/2,-1/2,-1/2$ at top
vertices $1,2,3$, respectively, and zero at the bottom. Adding the
constant $1/2$ gives the desired bound.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  dot/.style={circle,fill=ink,inner sep=1.65pt},
  bg/.style={black!45,line width=.66pt},
  use/.style={ink,line width=1.9pt}]
\foreach \x/\sel/\cost in {0/1/0,3.55/2/0,7.1/3/0,10.65/4/1}{
 \begin{scope}[xshift=\x cm]
  \foreach \i/\u/\v in {1/0/.64,2/-.99/0,3/.99/0}{
    \coordinate (a\i) at (\u,\v);
    \coordinate (b\i) at (\u,\v-1.42);
  }
  \draw[bg] (a1)--(a2)--(a3)--cycle (b1)--(b2)--(b3)--cycle;
  \foreach \i in {1,2,3}{\draw[bg] (a\i)--(b\i);}
  \ifnum\sel=4
    \foreach \i in {1,2,3}{\draw[use] (a\i)--(b\i);}
  \else
    \draw[use] (a\sel)--(b\sel);
    \ifcase\sel\or
      \draw[use] (a2)--(a3) (b2)--(b3);
    \or
      \draw[use] (a1)--(a3) (b1)--(b3);
    \or
      \draw[use] (a1)--(a2) (b1)--(b2);
    \fi
  \fi
  \foreach \i in {1,2,3}{
    \node[dot] at (a\i) {}; \node[dot] at (b\i) {};
  }
  \node[below,font=\small] at (0,-1.55) {cost $\cost$};
  \ifnum\sel=1
    \node[font=\small,text=rust] at (-.34,-.44) {$+1$};
    \node[font=\small,text=rust] at (.59,-.24) {$-1$};
    \node[font=\scriptsize,above,inner sep=4pt] at (a1) {$1$};
    \node[font=\scriptsize,left,inner sep=4pt] at (a2) {$2$};
    \node[font=\scriptsize,right,inner sep=4pt] at (a3) {$3$};
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The four perfect matchings of the prism. Thick edges are selected.
The first drawing marks the two nonzero costs, common to all four drawings.}
\label{fig:prism}
\end{figure}

The linear bound on the number of parity prices is also sharp.
Join $k$ disjoint prisms in a path by zero-cost bridges. No perfect
matching uses a bridge, by parity. In one prism put weight $1/2$ on
each triangle edge and zero on each vertical edge, using the
corresponding local mixtures of singletons. Take integral optimum
matchings in all other prisms. The means agree and the cost is
$-1/2$. Some positively priced inequality of any attaining certificate
must cut off this point. Its target must have even weight on every
integral prism, since an odd target there would already contribute
at least one discrepancy. Thus the target is odd precisely on the
fractional prism. Varying that prism requires at least $k$ terms.
Appendix~\ref{app:six} gives a different example involving a factor
that has no matching realization.
\subsection{Eliminating the auxiliary factors}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:cert}]
For an optimal assignment take the primary coordinates of the final
prices. For infeasibility use the speeds from~\eqref{eq:ray} as prices
and set all costs to zero. In either case we have a bound in the
normalized instance of the form
\begin{equation}\label{eq:normdual}
 \min_{(b_i)}\left\{
       \sum_i g_i(b_i)+\sum_u p_u\left(1-\sum_i z_{iu}(b_i)\right)
             \right\},
\end{equation}
where the $b_i$ are independent base rows. This value is the optimum
in the first case and one in the second. We transform the expression
into a certificate on $G$ without decreasing the bound.

Order the path of demands replacing each edge $e$ from its first
end to its second, and let $\ell(e)$ be its first leaf. Take any
independent tuple $R$ of original rows. Complement ports as in the
normalization. Starting at the second end, assign the intervening
$00,11$ factors backwards so that every demand except possibly the
first on each path is met. If $t_e$ is the complement bit at the
first end, the two bits at $\ell(e)$ are then
\[
                        a_e\xor t_e,\qquad 1-(b_e\xor t_e).
\]
This follows from the parity of the path length. Their sum minus one
is $(1-2t_e)(a_e-b_e)$. Thus the entire leaf contribution in
\eqref{eq:normdual} equals the edge term of~\eqref{eq:dual} with
\begin{equation}\label{eq:gamma}
                         \gamma_e=(1-2t_e)p_{\ell(e)} .
\end{equation}

For a blossom $B$, let $S_B$ be its descendant leaves and set
\[
                         U_B=\{e:\ell(e)\in S_B\}.
\]
Group each original factor with all the intervening factors on paths
whose second end is there. Within each group replace the ordinary sum
of the bits $z_{iB}$ by their xor. This can only decrease the sum,
so the contribution at $B$ can only increase because $p_B\ge 0$.
The resulting bit in the group at vertex $i$ has the form
\begin{equation}\label{eq:group}
                            \pi_i(U_B,r_i)\xor\alpha_i^B
\end{equation}
for a constant $\alpha_i^B$. Indeed, expand~\eqref{eq:view} down to
the leaves. Each nonfirst leaf in $S_B$ has both ends in the same
group and contributes the constant one. First leaves give the two
original endpoint bits up to complementation. This also accounts for
both ends of a loop.

Compute the constants by setting all original ports formally to zero
before complementing and assigning intervening rows. These all-zero
words need not be allowed. They agree across every edge, so every
leaf demand is met. By~\eqref{eq:odd} the total parity at $B$ is odd.
Hence $\alpha^B$ has odd weight.

With $q_B=p_B$ the expression in~\eqref{eq:dual} on $R$ is now at
least the normalized expression on its chosen extension, which is at
least~\eqref{eq:normdual}. Minimize over $R$. In the feasible case
weak duality gives equality. The edge sets are laminar, since they
are inverse images under $e\mapsto\ell(e)$ of descendant sets in a
forest. There are fewer than $n$ blossoms for $n>0$. Terms with empty
$U_B$ are nonpositive and can be dropped. Combine identical terms.
For the same $U$ and distinct odd $\alpha,\beta$, their Hamming
distance is at least two, so $D_{U,\alpha}+D_{U,\beta}\le0$
pointwise. Reducing both prices by their minimum therefore cannot
decrease the bound. This leaves distinct sets and preserves
half-integrality, which follows from Lemma~\ref{lem:half}.

In the infeasible case the priced blossoms are active and have speed
one. Their sets are pairwise disjoint. A nonzero $\gamma_e$ is $1$
or $-1$ and requires $\ell(e)$ itself to be active, so $e$ lies in
none of these sets. For a nonloop edge the term
$-\gamma_e(a_e-b_e)$ equals $D_{\{e\},\alpha}$ by taking $\alpha$
to be one only at the second end for $\gamma_e=1$, and only at the
first end for $\gamma_e=-1$. For a loop take $\alpha$ to be one at
its vertex, obtaining $|a_e-b_e|$, which dominates the term. The
result is a disjoint family of unit terms of minimum total payoff
at least one.

\lead{Completing a partition.}
Every disjoint family of unit terms can be completed to a partition
without decreasing its minimum payoff. If the unused edges form a nonempty
set $U$, at each factor choose a row maximizing its number of
discrepancies in the family. All maximizing rows there have the same
parity on $U$. Indeed their full parity is fixed and the xor of
their parities on the existing sets is the xor of the targets plus
the number of discrepancies modulo two.

Use these parities on $U$ as the new target. At each factor the
maximum number of discrepancies is unchanged, since the maximizers
have no new discrepancy and all other rows can gain at most one.
If the target has even weight, flip it at one factor. This increases
the sum of local maxima by at most one, paid for by the new term.
Finally, on any partition with odd targets the total payoff is
congruent to $\sum_i |r_i|$ modulo two. The positive lower bound
therefore gives~\eqref{eq:disjoint}. All conversions use only
polynomially many elementary operations on the tables and the forest.
\end{proof}

\subsection{Separation at prescribed local distributions}\label{sec:gap}

With two factors, separation of~\eqref{eq:lp} is easy. Map each local
row to the vector in $\Ftwo^E$ of its single-edge parities, using zero
on absent edges. The two odd targets require equal probabilities of
odd parity on every $U$. Subtract the two distributions on vectors.
If the difference is nonzero, split it at one coordinate into signed
tables $d_0,d_1$ on the remaining coordinates. Keep either $d_0+d_1$
or $d_0-d_1$ nonzero, including the edge in $U$ exactly for subtraction.
Iterating gives a nonzero difference of even-minus-odd probabilities,
hence a violation. The tables never grow. A single factor can be
padded with an empty scope.

\begin{theorem}\label{thm:separation}
Given rational distributions on the listed rows satisfying the edge
marginal equations, deciding whether any inequality~\eqref{eq:lp} is
violated is NP-complete. This holds on loopless multigraphs with
three factors, each permitting exactly the even sets of size at most four.
\end{theorem}
\begin{proof}
A set $U$ and an odd vector $\alpha$ certify a violation in polynomial
time. We reduce from unweighted Max-Cut~\cite{gjs}. Let $H$ have
vertex set $W$ and $h\ge1$ edges, and let $1\le K\le h$ be the
requested cut size.

Use three factors $A,B,C$. Put $|W|$ parallel edges indexed by $W$
between $A$ and $B$, two edges between $A$ and $C$, and two between
$B$ and $C$. At each factor the stated family is an even delta-matroid.
Indeed, for a prescribed addition at size four, one can exchange out
an element missing from the other set. In every other case any second
differing element works. The three tables have $O((|W|+1)^4)$ rows.

We specify three distributions separately, using the same names
for corresponding edge bits. Let $X\subseteq W$ be empty with
probability $1/2$ and otherwise the endpoint set of a uniformly random
edge of $H$. Write $Y,Y$ for the bits on the $AC$ edges and $Z,Z$
for the bits on the $BC$ edges. Set $q=(K-1)/(2h)$.
\begin{itemize}
\item At $A$ use $(X,Y,Y)$, with $Y$ a fair bit independent of $X$.
\item At $B$ use $(X,Z,Z)$, with $Z=\ind{X\ne\varnothing}$.
\item At $C$ use $(Y,Y,Z,Z)$, with fair bits satisfying
      $\Pr(Y\ne Z)=q$.
\end{itemize}
These distributions are supported on allowed rows and agree on the
marginal of every edge.

Given $U$, let $S\subseteq W$ index its $AB$ edges and let $y,z$
be the parities of its numbers of $AC,BC$ edges. Put
$a=|\delta_H(S)|/(2h)$. This is the probability that $|X\cap S|$ is
odd. Since this event implies $Z=1$ at $B$, the three probabilities
of odd local parity are as follows.
\[
\begin{array}{c@{\qquad}ccc}
 \toprule
 (y,z)& A & B & C\\ \midrule
 (0,0)& a & a & 0\\
 (1,0)& 1/2 & a & 1/2\\
 (0,1)& a & 1/2-a & 1/2\\
 (1,1)& 1/2 & 1/2-a & q\\
 \bottomrule
\end{array}
\]
For three factors the four odd targets in~\eqref{eq:lp} say precisely
that these numbers satisfy the triangle inequalities and sum to at
most two. As $0\le a,q\le 1/2$, the only possible violation is in
the last row, where the first entry exceeds the sum of the others
exactly when $a>q$. All choices of $S,y,z$ occur. Thus a violation
exists exactly when $H$ has a cut of size at least $K$.
\end{proof}

\begin{example}[Failure of joint realizability]\label{ex:gap}
Take $H$ to be a triangle and $K=3$. The largest cut has size two,
so the distributions above satisfy every parity inequality. All
three tables now allow every even set. In any joint distribution on
consistent assignments with these local laws, $Y$ would be independent
of $X$ and hence of $Z=\ind{X\ne\varnothing}$. This would force
$\Pr(Y\ne Z)=1/2$, while the prescribed value is $1/3$. Thus the
projection in Corollary~\ref{cor:lp} is essential.
\end{example}

For the projected polytope one can separate in polynomial time by
the optimization--separation equivalence~\cite[Theorem~6.4.9]{gls}.
Its vertices are binary and signed edge weights give an optimization
oracle. In the space of local distributions, arbitrary linear objectives
on their entries need not satisfy~\eqref{eq:exchange}.

\Needspace{12\baselineskip}

\section{Valued constraint satisfaction}\label{sec:vcsp}

A Boolean cost function takes values in $\Q\cup\{+\infty\}$, with
finite support consisting of its allowed words. A valued constraint
satisfaction problem (VCSP) minimizes a sum of such functions applied
to tuples of variables, allowing a nonnegative rational multiplier
for each term. A zero multiplier retains the support. A
\emph{language} is a set of available functions. Throughout this
section we assume positive arities and nonempty supports. A term of
empty support makes the instance infeasible, and nullary constants
can be added back after optimization.

\subsection{At most two occurrences}

\begin{corollary}[Fulla's edge VCSP conjecture]\label{cor:fulla}
A Boolean VCSP with each variable occurring at most twice and each
function a valuated even delta-matroid is solvable in strongly
polynomial time for explicit tables.
\end{corollary}
\begin{proof}
Nonnegative scaling preserves~\eqref{eq:exchange}. A variable
occurring twice gives an edge, possibly a loop. Ignore unused variables.
In every tuple of local rows the xor of all its bits is the fixed
xor of the local parities. In an assignment, double occurrences
cancel. Thus the bits on the singly occurring variables have a
prescribed total parity. Impose just this condition at their free
ends. It can be represented with linearly many rows by a chain of
ternary constraints $a\xor b\xor c=0$ computing successive prefix
parities, with the last result pinned. For one free end use a pin,
and for none check the required parity. Every added constraint is a
zero-cost even delta-matroid. Now apply Theorem~\ref{thm:main}.
\end{proof}

This proves Conjecture~4.28 of~\cite{fulla} with the occurrence
count taken in the incidence multigraph. For a fixed finite language
the tables are of constant size. The explicit-table formulation also
allows the functions and their arities to vary with the instance.

\lead{Independent ends with pair costs.}
There is a useful variant in which the ends $a,b$ of an edge have
their own bits. A finite rational cost on them can be written
\[
  C(a,b)=C_{00}+A a+B b+D(a\xor b),\qquad
  D=\tfrac12(C_{10}+C_{01}-C_{00}-C_{11}),
\]
where $A=C_{10}-C_{00}-D$ and $B=C_{01}-C_{00}-D$.
Introduce a ternary even constraint exposing $a\xor b$, assign the
three linear costs, and use the parity chain above for the free
outputs. Equivalently, absorb each linear cost into one incident
table. This permits arbitrary finite pair costs together with local
valuations. Section~\ref{sec:disagree} treats the case of disagreement
costs alone in more detail.

\subsection{Planar Boolean valued CSPs}\label{sec:planar}

We use the convention of Dvo\v r\'ak and Kupec~\cite{dk} and
Fulla~\cite[Definition~4.1]{fulla}. The bipartite incidence multigraph
of variables and constraints must admit a plane embedding in which the
clockwise order at each constraint is its argument order, up to cyclic
shift. Occurrences are counted with multiplicity. Such an embedding
can be found in polynomial time by planarity testing with oriented
embedding constraints~\cite{gkm}.

A function $\phi$ of arity $k\ge1$ is \emph{self-complementary} if
$\phi(s)=\phi(\overline s)$ for every word $s$, including forbidden
words. For such a function define
\[
 \diff(s)_j=s_j\xor s_{j+1}\quad(s_{k+1}=s_1),
 \qquad
 \diff(\phi)(y)=
    \begin{cases}
       \phi(s) &\text{if }y=\diff(s),\\
       +\infty &\text{if }|y|\text{ is odd}.
    \end{cases}
\]
Every even word has exactly two complementary preimages, so this is
well defined.

For clarity, a tuple of $k$ Boolean operations $(g_1,\ldots,g_k)$
of arity $k$ is a \emph{multimorphism} of a language if, for every
function of the language and any $k$ feasible input words, applying
the operations coordinatewise gives $k$ words of no greater total
cost. Let $c_0,c_1$ be unary constants, $M$ ternary majority and
$P$ ternary xor (minority).

\begin{theorem}[Planar Boolean dichotomy]\label{thm:planar}
Let $\Gamma$ be a fixed finite Boolean valued constraint language.
Its planar VCSP is polynomial-time solvable if at least one of the
following holds.
\begin{enumerate}
\item All functions in $\Gamma$ have a common multimorphism from the list
\[
 (c_0),\ (c_1),\ (\min,\min),\ (\max,\max),\ (\min,\max),\
 (M,M,M),\ (P,P,P),\ (M,M,P).
\]
\item Every $\phi\in\Gamma$ is self-complementary and every
$\diff(\phi)$ is a valuated even delta-matroid on its finite support.
\end{enumerate}
In all other cases the planar VCSP is NP-hard.
\end{theorem}
\begin{proof}
The first case is the unrestricted Boolean dichotomy of Cohen,
Cooper, Jeavons and Krokhin~\cite[Theorem~7.1]{ccjk}. Costs can be
shifted by constants to make their finite values nonnegative.
Outside that list the unrestricted problem is NP-hard. For such
languages, self-complementarity is necessary for planar tractability
by Fulla and \v Zivn\'y~\cite{fz}. More precisely, the hardness
statements of Fulla~\cite[Theorems~4.36 and~4.41]{fulla} give
NP-hardness if self-complementarity fails or if, for a
self-complementary language, a difference function fails valuated
exchange.

It remains to show sufficiency in (ii). We recall the reduction of
Fulla~\cite[Theorem~4.23]{fulla}, extending the construction
of~\cite{dk}. Work component by component. Around each constraint
draw a face whose successive vertices are its argument variables,
using a separate edge for each consecutive pair, including the last
and first. This is obtained by following the two sides of each
incidence in a narrow neighborhood of the embedded constraint star.
Loops, parallel edges and repeated boundary vertices are allowed.
The resulting plane graph has the variables as vertices and a
designated face for each constraint.

Use a bit on every edge of this graph. On each designated face put
$\diff(\phi)$ with the original multiplier. On each remaining face
require even parity along its boundary walk, counting repeated edges
with multiplicity. Use the ternary chain above for long faces. The
instance has linear size for fixed $\Gamma$ and each edge has two
sides, so Corollary~\ref{cor:fulla} applies.

Any vertex labeling gives the edge bits by taking the xor of the
two labels at each edge. Conversely, in a feasible edge assignment
the xor on every face boundary vanishes. Face boundaries span the
cycle space over $\Ftwo$ in a connected plane graph, so every closed
walk has xor zero. Choose a starting label and propagate along paths
to recover the vertex labels. The cost on each designated face is
preserved by the definition of $\diff(\phi)$.
\end{proof}

If only planarity of the incidence multigraph is required, with no
prescribed order, the criterion applies to the closure of $\Gamma$
under permutations of arguments. Indeed, one can read the orders
from a planar embedding and permute the functions accordingly.
Conversely an ordered instance over this closure becomes an unordered
one over $\Gamma$ by permuting the arguments in each scope.

\subsection{The boundaries of the input model}\label{sec:scope}

The valuation hypothesis is sharp in the following sense. Allow
arbitrary signed edge weights and the zero-cost constraints consisting
of unary pins, binary equality and disequality, and ternary exactly-one.
All are even delta-matroids.

\begin{proposition}\label{prop:sharp}
Adjoining any one fixed rational table of nonempty constant-parity
support that fails~\eqref{eq:exchange} makes this edge optimization
problem NP-hard.
\end{proposition}
\begin{proof}
We first obtain a linear tilt with just two minimizing words $x,y$
at distance at least four. A constant-parity family failing exchange
has a convex hull edge of length at least four in Hamming distance.
Indeed, for a failed exchange pin all common coordinates of its two
words and optimize the prescribed differing coordinate toward the
second word. An improving edge at the first word cannot have length
two.

If the support is an even delta-matroid, Murota's
characterization~\cite[Theorem~2.2]{murota} gives a tilt whose
minimizers fail exchange. A small further tilt exposes just the
endpoints of such a long edge. If the support itself fails exchange,
expose a long edge directly. Scale the exposing functional sufficiently
large and add a linear correction equating the two endpoint costs.
All tilts may be rational since the finite systems defining the
minima have rational data.

Realize the tilt by edge costs at each copy of the table. At its
minimum, pin the common coordinates and complement individual
differing coordinates by disequality wires so that the remaining
ports carry a common bit. Their number is even and at least four.
Connect surplus ports in pairs by equality, leaving a four-port
equality at minimum cost. A tree of these equalities can expose any
even number of copies of one bit starting at four. For two copies
use binary equality.

Reduce positive one-in-three satisfiability~\cite{schaefer} by
duplicating every clause, so each variable has even occurrence count.
Distribute its bit to the occurrences by these equalities and use an
exactly-one factor for each clause. The objective reaches the sum
of the individual tilted minima exactly when the formula is satisfiable.
Each port is used once, and costs on a wire can be added if both ends
contribute to its tilt.
\end{proof}

\lead{Membership oracles.}
For completeness, partition $2s$ elements into $s$ pairs, $s\ge4$,
and take $k=\lfloor s/2\rfloor$. At a central factor allow all
$2k$-sets except the unions of $k$ whole pairs. Require equality on
each pair at its other ends. This instance is infeasible, and restoring
any one excluded set makes it feasible. Both central families are
even delta-matroids. The excluded sets are pairwise at distance at
least four. In an exchange at distance at least four there are at
least two partners preserving size, and the resulting rows are at
distance two from each other. At least one is allowed. At distance
two use the other endpoint.

Thus a deterministic membership algorithm can require $\binom{s}{k}$
queries. Even a linear minimization oracle returning one optimal row
can be simulated here with one membership query. Test a cheapest
unrestricted $2k$-set. If it is excluded, its cheapest one-swap
neighbor is allowed and is at least as cheap as every other distinct
$2k$-set, by sorting. This illustrates the input distinction in
Theorem~\ref{thm:main}.

\section{Compact tables and integer variables}\label{sec:compact}

The proof of correctness is independent of the way local rows are
accessed. We give an alternative to scanning the tables. This also
identifies what must be available beyond an oracle for ordinary
linear optimization on a local family.

\subsection{Minima over lists of networks}

A \emph{network} on ports $P$ is an instance of
Corollary~\ref{cor:fulla} with explicit tables and a distinguished
once-occurring Boolean variable for each port. Its value $h(x)$ is
the minimum cost of an extension of $x$ to the remaining variables,
or $+\infty$ if there is none. We allow a constant term and linear
costs, which can be assigned to any occurrence of a variable.

\begin{theorem}\label{thm:compact}
At each factor one may specify the local cost, including forbidden
rows, as the pointwise minimum of a finite list of networks on its
ports. Under the promise that the resulting function is a valuation
on an even delta-matroid, the optimization and certificate
constructions of Theorems~\ref{thm:main} and~\ref{thm:cert} take
strongly polynomial time in the size of this description.
\end{theorem}
\begin{proof}
We run the algorithm on the implicit tables. For a single normalized
factor we will need to minimize its cost plus arbitrary linear
charges on the bits $z_u$ in its current forest. We may prescribe
any visible bits and impose a specified star at any subset of its
blossoms. We require a minimizing base row as well as the value.

For each network in the list, connect its ports to the forest.
Use binary disequality for a complemented port and a chain of
ternary parity constraints for each unrestricted projection~\eqref{eq:view}.
A restricted projection with center $k$ has the explicit rows
$(k,0),(k\dd\{j\},1)$ for its child ports $j$. Add the requested
charges and pin the prescribed bits. Each variable occurs at most
twice, once where it is produced and at most once where it is used.
The added tables have polynomial size. Solve these instances by
Corollary~\ref{cor:fulla} and take the least of the answers. These
calls use only the explicit-table algorithm.

The charges can be rational vectors in lexicographic order. To use
scalar calls, first clear their denominators and those of all other
costs with a common multiplier. Take an integer $M$ bounding the absolute value
of every coordinate of every finite assignment cost, for example
by summing bounds for the individual terms. Use radix $2M+2$, with
the first coordinate most significant. A unit difference dominates
the remaining digits even for signed costs. This conversion has
polynomial bit length and uses polynomially many arithmetic operations.

An initial call without pins finds a row to complement or detects
empty support. Twice the sum of absolute bounds for the input terms
bounds every local cost range for initialization. A call at the
current prices finds $\mu_i$. Pinning the visible word to $x_i$
with two bits toggled gives the minimum cost of a candidate pair.
This tests tightness and gives the slack for Algorithm~\ref{alg:queue}.
There are $O((m+1)^2)$ pairs per search. In lifting, the choices
already made are equivalent to a partial
system of stars by the proof of Lemma~\ref{lem:fixed}. We can
therefore obtain the needed witnesses by the same calls.

Alternatively, one can compute a factor's least row bound
in~\eqref{eq:step} directly. Put $s(b)=c_i(b)-\mu_i\ge0$ and
$g(b)=G_i(b)$. Maximize $g$, breaking ties by minimizing $s$,
using a leading coordinate $-g$. If the maximum is nonpositive
there is no bound. Otherwise, at the returned row $b$ set
$\theta=s(b)/g(b)$ and minimize
\[
                          s(b')-\theta g(b').
\]
If the minimum is zero, $\theta$ is the least ratio. If it is
negative, the new minimizing row has positive gain and a strictly
smaller ratio. Replace $b$ by this row and repeat.

Each replacement strictly decreases the positive integer gain.
For the first replacement this follows from the tie rule. Thereafter
the old row was a minimizer at a larger parameter and is strictly
beaten at the current parameter. Comparing the two affine functions
at the two parameters shows that the new row has smaller gain.
Thus at most $n$ ratio tests are needed. Every trial is a current
slack divided by an integer at most $n$, independently of earlier
trials.

The event bound is unchanged. Each implicit finite cost is a sum
of input terms from a single network, so the denominator and growth
estimates of Section~\ref{sec:basiccost} still apply.

The forest and complements give the certificate up to the partition
completion in Section~\ref{sec:transfer}. At that step we must maximize
the number of discrepancies at each factor. Set all finite network
costs to zero, retaining the supports. Compute the parities on the
disjoint sets by ternary chains and charge $-1$ per discrepancy.
A minimizing extension supplies the required row. To evaluate
\eqref{eq:dual} directly, retain the original costs and compute the
parities in order of inclusion, feeding each bit into the next
larger set. Laminarity ensures at most two occurrences per bit.
\end{proof}

\subsection{Integer variables occurring at most twice}

Splitting integer coordinates into Boolean ports is useful in reductions
to edge CSPs, for example in the work of Iwamasa, Kobayashi and
Takazawa~\cite{ikt} on restricted matchings. Theorem~\ref{thm:compact}
allows this splitting even when the resulting Boolean tables would
be too large to list.

A unit step from $x$ toward $y$ in an integer lattice adds or subtracts
one in a single coordinate, decreasing $\|x-y\|_1$ by one. A function
$f$ on a finite set of integer vectors is \emph{jump M-convex}
\cite{kmt,murotanat} if for every two rows $x,y$ and every such
step $s$ there is a step $t$ from $x+s$ toward $y$ such that
$x+s+t,y-s-t$ are rows and
\begin{equation}\label{eq:jump}
                  f(x)+f(y)\ge f(x+s+t)+f(y-s-t).
\end{equation}
The two steps may use the same coordinate.

\begin{corollary}\label{cor:integer}
One can minimize a sum of explicitly listed rational jump M-convex
functions of integer variables in strongly polynomial time if each
variable occurs at most twice. Binary encoding of the integer entries
is allowed. One may also include a separable convex cost on the
variables, given by its values on the relevant integer intervals.
\end{corollary}
\begin{proof}
Intersect the ranges from the occurrences of each variable, taking
the interval from the least to the greatest listed value at each
occurrence. Reject an empty intersection. Restrict each table to
the resulting box, reject any empty table, and translate each
interval to $[0,d]$. The exchange property survives since the
exchanged rows are between the two initial rows coordinatewise.
The widths $d$ are polynomially bounded. In a table with $l$ rows
one can go from any row to any other by distinct rows reducing the
distance by two at each exchange. Hence each original coordinate
range has width at most $2(l-1)$.

Replace a variable of range $[0,d]$ by $d$ Boolean variables shared
between its occurrences. Interpret a block of $d$ ports by its number
of ones, allowing every choice with that count. Assign the cost
of the corresponding integer row. This is the Boolean case of
splitting~\cite{kmt}. To see exchange directly, prescribe one differing
bit of two words. If an opposite change occurs in the same block,
exchange these two bits, preserving both count vectors. Otherwise
the bit gives a unit step toward the other count vector.
Use~\eqref{eq:jump} and choose a remaining differing bit for the
second step. The exchange paths above give constant parity of all
row sums. Thus the split function is a valuation on an even
delta-matroid.

Use one network per integer row, with the row cost as its constant.
For a prescribed block count $j$ introduce $j$ slots, each with an
exactly-one constraint. Connect each port to every slot by a separate
variable. At the port allow the empty row or the port together with
one of its slot variables. This is an even delta-matroid, and the
network permits precisely the choices of $j$ ports. Its size is
polynomial in $d$. Blocks of width zero require no ports.

For a convex cost $w$ in the translated coordinate, add $w(0)$
and give the Boolean copies costs $w(k)-w(k-1)$ for $1\le k\le d$.
At count $j$ one may select the first $j$ copies at every occurrence,
which is cheapest because the increments are nondecreasing. Thus
the optimal cost is preserved. Close singly occurring bits as in
Corollary~\ref{cor:fulla} and apply Theorem~\ref{thm:compact}.
\end{proof}

The corollary also holds for \emph{jump M$^\natural$-convex}
functions, for which the simultaneous exchange may use just the first
step if the two resulting rows are allowed and the corresponding
cost inequality holds. By Murota's parity embedding~\cite{murotanat},
adjoining the parity of the row sum as one more coordinate makes
such a function jump M-convex. Give each function its own private
parity variable. These new variables occur only once.

\section{A min--max theorem for disagreements}\label{sec:disagree}

We return to the objective of minimizing disagreements between ends.
Here all local costs are zero, the tables are nonempty, and $R$ ranges
over $\prod_i\F_i$. Let $z_e(R)=a_e\xor b_e$ and let $c_e\ge0$ be
rational penalties. We will use the same local parities as in
Section~\ref{sec:certificates}.

\begin{theorem}[Packing parity inequalities]\label{thm:packing}
The minimum disagreement cost is
\begin{equation}\label{eq:pack}
 \min_R\sum_e c_e z_e(R)
   =\max_{q\ge0}\ \min_R\sum_{U,\alpha}q_{U,\alpha}D_{U,\alpha}(R),
 \qquad
 \sum_{U\ni e,\alpha}q_{U,\alpha}\le c_e\quad(e\in E),
\end{equation}
where $U$ is nonempty and $|\alpha|$ is odd. There is an optimal
packing with $O(m^2)$ nonzero prices, computable in strongly polynomial
time. Integral penalties admit integral prices. In particular for
unit penalties the maximum is attained by a partition of $E$,
each part with price one.
\end{theorem}

For given prices the inner minimum equals
\[
  \sum_{U,\alpha}q_{U,\alpha}
  -\sum_i\max_{r_i\in\F_i}
     \sum_{U,\alpha} q_{U,\alpha}\ind{\pi_i(U,r_i)\ne\alpha_i}.
\]
Thus a disjoint family certifying $d$ disagreements can be checked
by local scans. Weak duality follows from
$D_{U,\alpha}(R)\le\sum_{e\in U}z_e(R)$ pointwise. We prove attainment
first for a subset of edges with unit penalties.

\subsection{Packing disjoint sets on a specified subset}\label{sec:unit}

Fix $S\subseteq E$ and let $\delta=\min_R\sum_{e\in S}z_e(R)$.
We seek disjoint sets contained in $S$ whose total payoff
\eqref{eq:payoff} is at least $\delta$ on every $R$. For $\delta=0$
the empty family suffices. For $\delta>0$ the idea is to enforce
a budget of $t=\delta-1$ disagreements by a matching gadget.
Infeasibility gives a partition by Theorem~\ref{thm:cert}. We will
turn this partition into one on a subset of $S$.

\lead{The auxiliary instance.}
Separate the two ports of every edge, calling the ports on edges
of $S$ \emph{charged} and the rest \emph{free}. Add two more free
ports at two new unary factors. Pin one to zero and the other so that
the total parity of the rows at the original factors and the two
pins is $t\bmod 2$. Call this side of the instance the \emph{row
side}. Write $P$ for the set of its ports. In particular $|P|$ is even.

Join each port to its own terminal. A \emph{charged pair} consists
of the two ports of an edge in $S$. The gadget allows the terminal words
\begin{equation}\label{eq:gadget}
 \mathcal Y=\left\{y\in\{0,1\}^P:
     |y|\equiv t\pmod 2,\
     \#\{\text{charged pairs with unequal bits in }y\}\le t\right\}.
\end{equation}

To implement this table, add $t$ extra vertices. Join the terminals
of each charged pair, join every charged terminal to every extra
vertex, and make the free terminals and extra vertices together a
clique. Require exactly one selection at every gadget vertex.
For a prescribed $y$ the terminals with bit zero must be matched
internally. The number of vertices to match is $|P|-|y|+t$, and
each unequal charged pair needs a distinct extra vertex. Conversely,
given~\eqref{eq:gadget}, match the zero terminals of those pairs to
distinct extra vertices and match each charged zero-zero pair
internally. The remaining clique has even order and can be matched.
This proves~\eqref{eq:gadget} and uses $O((m+1)^2)$ additional rows.

Agreement with the row side would require at least $\delta$ unequal
charged pairs, so this instance is infeasible. Its total row parity
is even, since the gadget has $|P|+t$ exactly-one vertices.
Thus~\eqref{eq:disjoint} gives a partition with payoff at least two.

\lead{An inequality on blocks of ports.}
In each term merge the gadget vertices by taking the xor of their
discrepancy bits. As in~\eqref{eq:group}, this only increases the
payoff. Evaluate the inequality on any tuple $R$ on the row side
and any matching extension of a word $y\in\mathcal Y$. Internal
matching edges cancel in the xor. The edges between the two sides
now give a partition of $P$ into blocks $P_j$. Terms with no such
edge have nonpositive payoff by oddness of the target and are discarded.

Let $\alpha_i^j$ be the target at a row factor $i$ and $\beta_j$
the xor of the targets within the gadget. Write $\pi_j(y)$ for the
parity on $P_j$ and let $m_j(R)$ count the discrepancies on the
row side for block $j$. Since the targets have odd total parity,
putting $g_j=1\xor\beta_j$ gives
\[
 g_j=\bigoplus_i\alpha_i^j,\qquad
 1-\ind{\pi_j(y)\ne\beta_j}=\ind{\pi_j(y)\ne g_j}.
\]
Consequently the certificate says
\begin{equation}\label{eq:block}
 \sum_j\ind{\pi_j(y)\ne g_j}\ \ge\
                      2+\sum_j m_j(R)
       \qquad (y\in\mathcal Y,\ R\text{ arbitrary}).
\end{equation}

\lead{Repairing block parities.}
Form a graph on the blocks. Join the blocks of the two ports of
each charged pair and join all blocks containing free ports to
each other. Starting from the zero word, we can toggle the parities
of the two ends of a graph edge by flipping both bits of a charged
pair or two free bits. These operations preserve total even parity
and equality in every charged pair. Using paths, we can therefore
realize any even set of odd blocks within each component.

Call a component \emph{odd} if the xor of its $g_j$ is one, and
let $k$ count the odd components. By the preceding argument there is
an even word with equal charged pairs and exactly one missed target
$g_j$ per odd component. If $k\le t$, flip one port of each missed
block. If the total parity is wrong, then $k<t$ and we may flip one
more arbitrary port. The resulting word lies in $\mathcal Y$ and
misses at most one target, contradicting~\eqref{eq:block}.

Thus $k>t$. Correct just $t$ misses by one flip each. This gives
a word in $\mathcal Y$ with $k-t$ misses, so
\begin{equation}\label{eq:budget}
                       \sum_j m_j(R)\le k-t-2
                       \qquad\text{for every }R .
\end{equation}

\lead{Returning to the charged edges.}
Keep the odd components containing no free port. At most one odd
component is lost, because the free blocks form a clique. Each kept
component $C$ consists of whole charged pairs and gives a nonempty
set $U_C\subseteq S$. Use the target
$\alpha_i^C=\bigoplus_{j\in C}\alpha_i^j$ at each row factor.
This target has odd weight. Each new discrepancy is an xor of old
discrepancies, so by~\eqref{eq:budget} the total payoff is at least
\[
                           (k-1)-(k-t-2)=t+1=\delta .
\]
If a target is one at a pin, the corresponding term is nonpositive
since $U_C$ contains no free port. Drop all such terms and delete the
two pin coordinates from the remaining targets. The required sets
are disjoint. When $S=E$ the completion argument in
Section~\ref{sec:transfer} gives a partition of $E$.

\subsection{From unit to arbitrary penalties}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
The attainable disagreement words $z(R)$ form an even delta-matroid.
Take the product of the zero-cost local tables and apply parity
projection to the two ports of each edge with reference zero.
Lemma~\ref{lem:projection} gives the assertion. This product is
used only in the proof.

Order the edges by nonincreasing penalties $c_1\ge\cdots\ge c_m$.
The lexicographically least attainable disagreement word minimizes
every nonnegative objective with this order of coefficients.
Indeed, among the minimizers of such an objective choose the
lexicographically least one. If it differs from the least attainable
word, at their first difference it has a one. Exchange this bit
toward the latter word. The partner is later and its cost is at most
the saving, contradicting the choice of minimizer.

One can find this word by feasibility tests alone~\cite{kkr}. At
each step try to set the next disagreement bit to zero. Use equality
or disequality on prescribed pairs, leaving the other ports free as
in Section~\ref{sec:vcsp}.

In particular a single word minimizes the number of disagreements
in every prefix $S_j=\{1,\ldots,j\}$. With $c_{m+1}=0$, the optimum
is therefore the sum of these prefix minima with coefficients
$c_j-c_{j+1}$. For each positive coefficient take the disjoint
family just constructed on $S_j$ and multiply its prices by that
coefficient. Adding these packings respects every edge capacity by
telescoping. The combined payoff at any $R$ is at least the weighted
sum of the prefix minima, which proves~\eqref{eq:pack}.

There are at most $m$ layers of at most $m$ terms, with integral
prices when $c$ is integral. The common optimizer gives all prefix
minima. The auxiliary graphs, the certificates of Theorem~\ref{thm:cert}
and the operations on blocks all take strongly polynomial time.
\end{proof}

\subsection{The matching case}

When every factor requires exactly one selection, the unit version of
Theorem~\ref{thm:packing} recovers the Tutte--Berge formula
\cite{berge,tutte}. Take a loopless graph without isolated vertices.
Writing $\nu(G)$ for its maximum matching size and $o(G)$ for the
number of odd components, we obtain
\[
             |V|-2\nu(G)=\max_{S\subseteq V}\big(o(G-S)-|S|\big).
\]
Indeed, edges chosen at both ends form a matching, and the number
of disagreements is the number of vertices left unmatched. Starting
with a maximum matching, let the remaining vertices choose arbitrary
incident edges. This realizes the left side. For the lower bound,
at most $|S|$ odd components of $G-S$ can be matched out to $S$.

Conversely, take a partition certificate attaining the minimum number
of disagreements. Let $A_j$ be the set of vertices targeted by part
$j$. Put a vertex in $B$ if it belongs to $A_j$ for every part $j$
incident to it, and put $S=V\setminus B$. At each vertex the local
parity word has a single one, in any incident part. Thus the maximum
number of discrepancies there is the number of targets containing
it, minus one on $B$ and plus one on $S$. The certified value is
\[
                     |B|-|S|-\sum_j(|A_j|-1).
\]
On $B$ join every pair of vertices in each $A_j\cap B$. The resulting
graph contains $G[B]$. For any component $C$ of this graph, the
terms $|A_j|-1$ meeting $C$ sum to at least $|C|-1$, by connectivity.
Their sum is even, so it is at least $|C|$ for even $C$.
Since adding edges cannot increase the number of odd components,
the certified value is at most $o(G-S)-|S|$, as claimed.

\subsection{Separation by parities and the diameter problem}\label{sec:diameter}

The two-factor case gives a way to separate disjoint even
delta-matroids. For a partition $\mathcal P$ of $E$, let
$\pi_{\mathcal P}(x)$ record the parity of $x$ on each part.
Write $d$ for Hamming distance and put
\[
           h_{\mathcal P,a}(x)=d(\pi_{\mathcal P}(x),a),
           \qquad a\in\{0,1\}^{\mathcal P}.
\]

\begin{corollary}\label{cor:distance}
For any two even delta-matroids $F,G$ on $E$,
\begin{equation}\label{eq:distance}
   \min_{x\in F,\,y\in G} d(x,y)
      =\max_{\mathcal P,a}
          \left(\min_{y\in G}h_{\mathcal P,a}(y)
                    -\max_{x\in F}h_{\mathcal P,a}(x)\right).
\end{equation}
In particular, $F$ and $G$ are disjoint if and only if, after
replacing each part by its parity and complementing some of the
resulting bits, every word of $G$ is heavier than every word of $F$.
\end{corollary}
\begin{proof}
Join two factors by $m$ parallel edges and use unit penalties in
Theorem~\ref{thm:packing}. In a partition certificate the two targets
on each part are opposite. Collect them into the words $a$ and
$\overline a$. The total payoff at $x,y$ is exactly
$h_{\mathcal P,a}(y)-h_{\mathcal P,a}(x)$.
\end{proof}

Taking $G$ to be the family of complements of a second even
delta-matroid gives a min--max formula for the delta-covering
problem~\cite[Section~4.2]{gim}. We spell out the symmetric case.
Geelen and Iwata~\cite[Sections~7--8]{gi} gave min--max theorems
for the diameter of a linear delta-matroid. The following formula
uses only partitions of the given ground set.

\begin{corollary}[Diameter]\label{cor:diameter}
Let $F$ be any even delta-matroid on $m$ elements. Then
\begin{equation}\label{eq:diameter}
  \operatorname{diam}(F)
  \coloneqq\max_{x,y\in F}d(x,y)
   =\min_{\mathcal P,a}\left(m-|\mathcal P|
                         +2\max_{x\in F}h_{\mathcal P,a}(x)\right),
\end{equation}
where the parts of $\mathcal P$ must all have odd size.
For listed families, optimizing partitions and targets in
\eqref{eq:distance} and~\eqref{eq:diameter} can be found in
strongly polynomial time.
\end{corollary}
\begin{proof}
For any disjoint collection $\mathcal O$ of odd sets, a pair $x,y$
can differ on every element of a member only if its two parities
differ there. Thus, for any target $a$,
\[
   d(x,y)\le m-|\mathcal O|+d(\pi_{\mathcal O}(x),\pi_{\mathcal O}(y))
             \le m-|\mathcal O|+2\max_{z\in F}h_{\mathcal O,a}(z).
\]
Here the definitions extend to a collection that need not cover $E$.

For equality take an optimal partition $\mathcal P$ in
\eqref{eq:distance} for $F$ and $G=\{\overline x:x\in F\}$.
Write $\mathcal O$ for its odd parts and let $r$ be the maximum of
$h_{\mathcal O,a|_{\mathcal O}}$ on $F$. For a row $x$ attaining $r$,
the parities of $x$ and $\overline x$ agree on all even parts and
are opposite on the others. Therefore
\[
  m-\operatorname{diam}(F)
    \le h_{\mathcal P,a}(\overline x)-h_{\mathcal P,a}(x)
    =|\mathcal O|-2r .
\]
This proves equality for the collection $\mathcal O$.

The remainder has even size. If $\mathcal O$ is nonempty, merge
the remainder into one of its parts. All rows attaining $r$ have
the same parity on the remainder, by constant total parity. Add
this bit modulo two to the target of the enlarged part. These rows
keep their scores and every other score can increase by at most one,
so the maximum is still $r$. If $\mathcal O$ is empty and $m>0$,
split $E$ into two odd parts and choose a target of parity opposite
to the rows of $F$. Every score is then one. For $m=0$ use the empty
partition. The constructions and Theorem~\ref{thm:packing} give
the algorithmic assertion.
\end{proof}

\lead{An example of Wang and Yan.}
Bouchet conjectured that the diameter equals twice the minimum,
over $x\in F$, of the maximum matching size in the pair graph at $x$.
Wang and Yan~\cite{wy} disproved this identity even for binary
delta-matroids. Their family illustrates the role of larger parts
in~\eqref{eq:diameter}.

Take odd $s\ge3$ and partition $E$ into $s+1$ odd sets
$W_0,\ldots,W_s$, each of size at least $s$. In the description
of~\cite[Eq.~(6)]{wy}, the allowed parity patterns are the empty
set and the pairs $\{0,j\}$ for $1\le j\le s$. All words with
these patterns are allowed. The target $\{0\}$ gives score one on
every row. Thus~\eqref{eq:diameter} bounds the diameter by $m-s+1$.
Equality is witnessed by the empty word and the word omitting just
one element from each of $W_2,\ldots,W_s$. In contrast, the pair
graph at every row has a perfect matching. Each part is a clique,
and one part is completely joined to all others. This is $W_0$
at the empty pattern and $W_j$ at pattern $\{0,j\}$. Match one
vertex of each other part to a different vertex of this part and
pair the remaining vertices within their parts.

\appendix
\section{Strong exchange}\label{app:strong}

We include a counting proof of the strong exchange theorem of
Wenzel~\cite{wenzel}. Suppose that simultaneous exchange fails for
a prescribed port $a$ of a pair $x,y$ with $D=x\dd y$ of minimum
size among all failures. For $z=x,y$ let
\[
        A_z=\{b\in D\setminus\{a\}:z\dd\{a,b\}\in\F\}.
\]
By assumption $A_x,A_y$ are disjoint.

Every feasible toggle $ij$ at $x$ with $i,j\in D$ meets $A_x$.
If one end is $a$ this is the definition. Otherwise apply minimality
to $x'=x\dd\{i,j\}$ and $y$ at $a$. We obtain
$b\in A_y\setminus\{i,j\}$ with $w=x'\dd\{a,b\}$ feasible.
Exchange at $a$ from $x$ toward $w$. The partner lies in $\{i,j,b\}$
and cannot be $b$, proving the claim.

Take $b\in A_x$ by ordinary exchange. Exchange from $y$ toward $x$
at $b$, obtaining $y'=y\dd\{b,j\}$. By minimality, $x\dd y'$ partitions
into pairs feasible at $x$, by the argument of Lemma~\ref{lem:local}(i)
on smaller differences. Each such pair meets $A_x$, as does the removed
pair $bj$. Thus $|A_x|\ge |D|/2$. Interchanging $x,y$ gives the same
bound for $A_y$. This contradicts disjointness in $D\setminus\{a\}$.

\section{A certificate beyond matching gadgets}\label{app:six}

Here is a connected edge-weighted instance in which one parity
inequality never suffices, but two nested inequalities do. We use
single digits for edges and write $025$ for the set $\{0,2,5\}$.
The nine weights, in order from edge $0$ through edge $8$, are
\[
                         (-5,5,0,5,5,3,3,-5,5).
\]
There are five factors and all allowed rows have local cost zero.
\[
\begin{array}{ccl}
 \toprule
 i&\text{incident edges}&\text{allowed sets}\\
 \midrule
 0&012345&\text{the family described below}\\
 1&367&3,\ 6,\ 7\\
 2&678&\varnothing,\ 67,\ 68\\
 3&014&\varnothing,\ 04,\ 14\\
 4&258&2,\ 5,\ 8\\
 \bottomrule
\end{array}
\]

At factor zero split the six ports into parts $025$ and $134$.
Start with all even sets. Delete the three pairs $01,23,45$ forming
a perfect matching between the parts, and the complements of the
other six cross pairs. Any odd word has at most two deleted neighbors.
For sizes one and five this follows from the degrees of the matching
and of the remaining cross pairs. For a three-set $J$, count matching
edges within $J$ and remaining cross pairs within $J^c$. The number
of matching edges within $J$ equals the number within $J^c$, so the
sum is just the number of cross pairs within $J^c$, at most two.
After a prescribed first flip at distance at least four, one of at
least three possible partners therefore works. This proves symmetric
exchange, since distance two is immediate.

In a matching realization, overlaying matchings for the empty and
full words would give disjoint alternating paths pairing all six
ports. Toggling any one of these pairs must be possible at both
words~\cite[Lemma~59 in the preprint]{kkr}.
Here the pairs admitting both toggles form two disjoint triangles,
which have no perfect matching.

\lead{Two prices.}
Selecting $68$ is feasible and costs eight. Order each edge from the
lower to the higher numbered factor. Use the following prices
in~\eqref{eq:dual},
\[
\begin{aligned}
  2\gamma &=(-3,-3,3,13,3,3,8,-8,3),\\
 (U_1,\supp\alpha^1,q_1)&=(67,\{1\},15/2),\\
 (U_2,\supp\alpha^2,q_2)&=(235678,\{0,1,4\},5).
\end{aligned}
\]
The five local minima are $-5,-1,0,0,3/2$. Adding $15/2+5$
gives eight.

\lead{One price.}
The following distributions obey the one-port marginal equations.
A pair of sets denotes their equal mixture, and a single set denotes
a point mass.
\[
\begin{array}{c@{\quad}ccccc@{\quad}r}
 \toprule
 &0&1&2&3&4&\text{cost}\\
 \midrule
 A&(02,24)&(6,7)&(\varnothing,67)&(04,\varnothing)&2&-1\\
 B&(0235,34)&3&\varnothing&(04,\varnothing)&(5,2)&13/2\\
 C&(04,0245)&(6,7)&(\varnothing,67)&04&(5,2)&1/2\\
 \bottomrule
\end{array}
\]
For a given $U$ the number of factors with different parities on
their two rows is even. Indeed, the ports that change between the
two rows are precisely those with mean $1/2$, and the two ends of
each edge have the same mean. If any factors have differing parities,
at least two contribute $1/2$ each in~\eqref{eq:lp}. Thus a violation
requires the parity of every supported row to agree with its target.

If one inequality excluded all three points, let $s_e=\ind{e\in U}$.
The rows $02,24,04$ at factor zero have empty symmetric difference,
so their common parity $\alpha_0$ is zero. Rows $24,34$ then give
$s_2=s_4=s_3$. The empty rows at factors two and three force
$\alpha_2=\alpha_3=0$. Row $3$ at factor one and row $2$ at factor
four give $\alpha_1=s_3$ and $\alpha_4=s_2$. This contradicts oddness
of $\alpha$. Every single inequality therefore leaves at least one
of the three strictly cheaper distributions feasible.

\section{A cubic number of price updates}\label{app:sharp}

\begin{proposition}\label{prop:sharpcount}
For each $k\ge2$ there is an edge-weighted instance on a simple graph
with $m=n=78k-8$ such that Algorithm~\ref{alg:main}, for a choice of
initial rows and root order, takes at least $k^2(k-1)$ price steps of
positive primary length. All local costs are zero. Each table lists
the bases of a graphic matroid on at most $13$ elements and has at most
$256$ rows. The edge weights are integers of magnitude $O(k^3)$.
\end{proposition}

The idea is to make $k$ passive blossoms track maxima of moving
prices. In each of $k$ phases the search reaches $k$ specified
blossoms one at a time. Between successive arrivals, the prices of
all $k$ passive blossoms must stop decreasing at distinct times.
We implement the maxima using small factors, so the example also has
$N=O(m)$. It gives a lower bound for this search with the indicated
choices.

\begin{proof}
We describe the normalized instance first. Prices, lengths and
equalities of prices in the construction refer to primary coordinates.
We explain below why the perturbation preserves the required events.

\lead{Two types of factors.}
A pair factor allows the empty row at cost zero and one specified
pair at a specified cost. A choice factor has a left port $f$ that
can be matched to any of its right ports. Some right ports $a$
also have a private left port $b$ that can be matched only to $a$.
The rows are the sets of endpoints of matchings in this bipartite
graph, including the empty matching. The only possible charge is a
linear cost on $f$.

We write $Y[\beta]$ for a right port with a private partner, to be
included in a blossom $Y$. After contraction, matching $f$ to this
port will have the effect of selecting $Y$ at price $p_Y+\beta$.
Here is the implementation of this notation.

\lead{Realizing different prices at one blossom.}
The occurrences of a given $Y$ are at distinct choice factors, with
distinct offsets $\beta_1>\cdots>\beta_s$. Make the corresponding
ports into demands $a_h,b_h$ for $1\le h\le s$. Add a demand
$a_{s+1}$ and put $\beta_{s+1}=\beta_s-1$. Use new pair factors
\[
  \{b_h,a_{h+1}\}\ \text{of cost }\beta_{h+1}-\beta_h\quad(1\le h\le s),
  \qquad
  \{a_{s+1},a_1\}\ \text{of cost }\beta_{s+1}+\beta_1 .
\]
This makes a cycle of length $2s+1$, using the private pairs
$\{a_h,b_h\}$ at the choice factors. See Figure~\ref{fig:offset}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  bit/.style={draw=ink,circle,inner sep=.3pt,minimum size=6.9mm,fill=white,font=\small},
  lab/.style={font=\small,fill=white,inner sep=1pt},
  priv/.style={teal,line width=1.3pt},
  sel/.style={ink,line width=1.55pt},
  ext/.style={black!70,densely dashed}]
\foreach \i/\x/\y/\n in {1/0/0/a_1,2/1.53/0/b_1,3/3.5/0/a_2,4/5.03/0/b_2,5/7/0/a_3,6/8.53/0/b_3,7/10.5/0/a_4}{
 \node[bit] (p\i) at (\x,\y) {$\n$};
}
\foreach \i/\j/\h in {1/2/1,3/4/2,5/6/3}{
 \draw[priv] (p\i)--(p\j);
 \draw[ext] (p\i)--++(0,1.08) node[above,lab] {$f_{\h}$};
}
\foreach \i/\j/\h/\l in {2/3/1/2,4/5/2/3,6/7/3/4}{
 \draw[sel] (p\i)--(p\j);
 \path (p\i)--node[lab,above=4pt] {$\beta_{\l}-\beta_{\h}$} (p\j);
}
\draw[black!75,rounded corners=6pt] (p1)--++(0,-.96) -|
     (p7);
\node[lab] at (5.25,-.96) {$\beta_4+\beta_1$};
\end{tikzpicture}
\caption{A blossom with three occurrences. Each $a_h$, $1\le h\le3$,
can be paired with $b_h$ or with the port $f_h$ at its choice factor.
The three thick links with costs $\beta_{h+1}-\beta_h$ are selected
before the search from $a_1$. The last link returns to $a_1$.}
\label{fig:offset}
\end{figure}

Suppose the initial leaf prices are $-C$, where $C$ exceeds twice
every absolute offset. During formation suppose also that no choice
factor would use the new $a_h$ for its port $f$. Start phases at
$b_1,\ldots,b_s$, then at $a_1$. Each $b_h$ reaches $a_{h+1}$
at price $C+\beta_{h+1}-\beta_h$, strictly before it could reach
$a_h$ at price $C$. Thus the first $s$ pair factors are selected.

The search from $a_1$ now follows the cycle through $b_1,a_2,\ldots$,
labeling the $a$'s positively and the $b$'s negatively. When
$p_{a_1}=\xi$, the prices at the reached demands are
\[
       p_{a_h}=\xi-\beta_1+\beta_h,\qquad
       p_{b_h}=-\xi+\beta_1-\beta_h .
\]
Indeed, both the selected pairs and the reached private pairs are
tight. The next $a_{h+1}$ is reached at
$\xi=-C+\beta_1-\beta_{h+1}$. These events occur in the stated order
before $\xi=\beta_1$. The return pair is slack until then and causes
a collision at $\xi=\beta_1$. Contract the entire cycle to $Y$.
The reference is the current assignment, with all private pairs
unused. Each private pair has reduced cost zero even including the
perturbation, by tightness at contraction. One can omit it without
changing the visible word. Using $a_h$ for $f$ now selects $Y$,
and the two price contributions at this right port total
$\beta_h+p_Y$ as claimed. The pair factors of the cycle have
constant visible bit zero.

\lead{The instance.}
Set
\[
 L=4k,\quad T=4kL,\quad V=(k+2)T,\quad
 G=V+T,\quad H=V+2T,\quad C=10H .
\]
The indices $i,j,\ell$ run from $1$ to $k$. We use $4k$ blossoms
\[
              X\in\{A_i,\ B_j,\ Z_j^+,\ Z_j^-\},
\]
a separate blossom $U_X$ for each of them, and $k$ blossoms $V_j$.
The $Z$'s transmit the search to the $V$'s. The two chains of $B$'s
track maxima over the odd and even indices separately. The $A$'s
compare these two maxima with different offsets.

\Needspace{10\baselineskip}
Give $f_X$ the right ports $X[0],U_X[0]$ and the entries in its
row below. Omit indices beyond $k$. Write $\delta_j=\lfloor(j-1)/2\rfloor$,
$\sigma\in\{+1,-1\}$, $\eta_+=1$, $\eta_-=2$.
\[
\begin{array}{cl}
 \toprule
 X&\text{further right ports at } f_X\\ \midrule
 A_i & B_2[-i],\quad B_1[-2i]\\
 B_j & B_{j+2}[-1],\quad V_j[\delta_j]\\
 Z_j^\sigma & Z_{j+1}^\sigma[-1],\quad
         U_{A_j}[-\eta_\sigma],\quad U_{B_j}[-\eta_\sigma],\quad
         V_j[j-1-T-\sigma jL]\\
 \bottomrule
\end{array}
\]
At a separate choice factor let $g_X$ have the single right port
$U_X[1]$ and cost $G+1$ on $g_X$. Similarly give $q_j$ the single
right port $V_j[k]$ and cost $V-jL+k$ on $q_j$.

For each $\ell$ take eight demands
$d_\ell,w_\ell,s_\ell,h_\ell,z_\ell,y_\ell,r_\ell,t_\ell$.
Put $\epsilon_\ell=(-1)^{\ell+1}$. Make a choice factor with
left port $d_\ell$ and right ports $w_\ell,s_\ell$ without private
partners and $Z_1^{\epsilon_\ell}[-\ell]$ with a private partner.
Use the following pair factors, suppressing $\ell$ in the first row.
\[
\begin{array}{c@{\quad}ccccc}
 \toprule
 \text{pair}& wh & yz & zr & sy & rt\\
 \text{cost}& H & 0 & C-2 & C-2 & -4-(k+1-\ell)T+\ell\\
 \bottomrule
\end{array}
\]
All unspecified costs are zero. Attach a separate forced zero at
each demand with only one port. The offsets for any one blossom
are distinct. We have $26k-4$ right ports with private partners,
one further demand per cycle, and $17k$ demands outside the cycles.
This gives $2(26k-4)+9k+17k=78k-8$ demands. The maximum local cost
range is $C-2$, as required for initial prices $-C$.

\lead{Only edge weights are needed.}
Use one original edge per demand. To specify the original rows,
complement all left ports at every choice factor. At the cycle pair
factors complement $a_{h+1}$ and, on the return pair, $a_1$.
At the five other pair factors complement the first named port.
Complement a forced zero precisely when its other end is
uncomplemented. Thus exactly one end of every edge is complemented.
The graph is simple. In particular successive occurrences of a
blossom are at different choice factors, and the extra demand
$a_{s+1}$ separates the last and first occurrences even for $s=1$.

After complementation a choice factor describes spanning trees of
the following multigraph. Join two vertices directly by parallel
edges for $f$ and for each right port without a private partner.
For every private pair add a separate path of length two between
the vertices. A tree chooses one edge of each such path and then
either a direct edge or the other edge of one path. This is precisely
the complemented matching rule. The largest factor has six paths
and one direct edge, hence $13$ ports and $2^6+6\cdot2^5=256$ rows.
Complemented pair factors are singletons on two parallel edges,
and pins use a bridge or a loop.

Place each nonzero pair cost on just one end, using the complemented
port for cycle pairs and $h,z,y,t$, respectively, for the four other
nonzero pairs in order. The other charges are on $g_X,q_j$. No edge
carries two charges. Make the charged port the first end and use
the stated edge weight there, negating it at a complemented port.
Choose the images of the zero rows for normalization. This recovers
the construction with no subdivisions, up to additive constants
in the tables.

\lead{Preparing the assignment.}
First use roots $w_\ell,s_\ell,z_\ell$ in that order for each $\ell$.
From $w_\ell$ match $d_\ell$ to $w_\ell$ at $p_{w_\ell}=C$.
From $s_\ell$ increase its price to $C$, allowing the switch from
$w_\ell$ to $s_\ell$. This labels $w_\ell$ positively. Both prices
then rise to $C+H$, and the augmentation uses $w_\ell h_\ell$,
leaving $d_\ell$ matched to $s_\ell$. From $z_\ell$ select
$y_\ell z_\ell$ at $p_{z_\ell}=C$. Both pairs of cost $C-2$ remain
slack, since $H<C-2$.

Now take the $X$'s in the order
\[
  Z_1^+,\ldots,Z_k^+,\quad Z_1^-,\ldots,Z_k^-,\quad
  A_1,\ldots,A_k,\quad B_1,\ldots,B_k .
\]
For each $X$ form $U_X$ and then $X$ by the cycle procedure.
After contracting $U_X$, continue the same phase from the new root.
At $p_{U_X}=C$ match $f_X$ to $U_X$. After contracting $X$, raise
$p_X$ to $C$. The switch at $f_X$ now labels $U_X$ positively,
and the two prices rise to $C+G$, where $g_X$ can take $U_X$.
Augment, leaving $f_X$ matched to $X$. As at the switch from $w_\ell$,
the pair dropping the old match receives at the old right port,
so it does not extend the search. Finally form each $V_j$ and
match it to $q_j$ at $p_{V_j}=C+V-jL$.

To check these assertions, the alternatives listed at $f_X$, apart
from $U_X$, use only cycles built later. During formation of a cycle
the right prices inside it are at most their offsets, strictly below
$C$. Hence no real left port uses these right ports during formation.
Once contracted, an occurrence of $X$ or $U_X$ at an earlier
$f$-factor has strictly negative offset, so even at $C+G$ it cannot
compete with that factor's choice. At a $d$-factor the current right
price is $C+H$. For $V_j$ all offers at $f$-factors stay below
$C+G$ since $\delta_j<T=G-V$. While $U_X$ is matched to $f_X$
at price $C$, it has a tight pair to the unlabeled $f_X$.
Once matched to $g_X$ it has a tight pair to that mate, as does
$V_j$ once matched to $q_j$. At every completed $X$ the alternative
$U_X$ remains tight. These facts exclude additional contacts and
passive changes during preparation.

\lead{The last $k$ phases.}
Use roots $r_1,\ldots,r_k$. Put $P_\ell=C+V-\ell T$ for
$0\le\ell\le k$. We show that at the start of phase $\ell$,
\begin{equation}\label{eq:phaseprices}
                   p_{V_j}=P_{\ell-1}-\epsilon_\ell jL .
\end{equation}
This holds for $\ell=1$. The search reaches $z_\ell$ at $p_{r_\ell}=-2$,
follows its selected pair to $y_\ell$ and reaches $s_\ell$ when
$p_{r_\ell}+p_{s_\ell}=2C-4$. The last equality persists as
\[
                         \rho=p_{s_\ell}+\ell
\]
decreases from $C+H+\ell$. The pair $r_\ell t_\ell$ reaches its
target at
\[
       p_{r_\ell}=C-4-(k+1-\ell)T+\ell,\qquad \rho=P_\ell-T .
\]
We verify that this is the only target and that, writing
$\sigma=\epsilon_\ell$, the prices evolve as
\begin{equation}\label{eq:motion}
 p_{V_j}=\min\{P_{\ell-1}-\sigma jL,\ \rho+T+\sigma jL\}.
\end{equation}

At the factor of $f_X$ the matched right port $X$ must maximize
the effective price among all right ports. Moreover it must tie
with some other port whenever $p_{U_X}>C$. Indeed $p_{f_X}=-C$,
so leaving $f_X$ unmatched is then strictly more expensive, and
a tie is required by the zero alternative at $X$. Thus
\begin{equation}\label{eq:maxprice}
 p_X=\max\bigl(\{p_{U_X}\}\cup
        \{p_Y+\beta:Y[\beta]\text{ is a further right port at } f_X\}\bigr).
\end{equation}
The tight pairs there are exactly switches to tied alternatives,
where a primary tie is used only when it is also tight in the
perturbation. At $d_\ell$ the selected $s_\ell$ likewise has to
maximize the right price. In particular $p_{Z_1^\sigma}\le\rho$.
Figure~\ref{fig:chains} shows the inequalities that will determine
the times at which the $A$'s stop moving.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.01cm,y=1cm,
 var/.style={circle,minimum size=8.4mm,inner sep=.3pt,draw=ink,
             line width=.75pt,font=\small,fill=white},
 dir/.style={ink,-{Latex[length=1.8mm]},line width=.85pt},
 alt/.style={teal,-{Latex[length=1.8mm]},line width=.95pt},
 lab/.style={font=\small,inner sep=1.4pt,fill=white}]
 \node[var] (s) at (-1.0,1.55) {$s_\ell$};
 \foreach \j/\y/\a/\b in {1/1.55/{-T-L}/0,2/0/{1-T-2L}/0,3/-1.55/{2-T-3L}/1}{
   \node[var] (z\j) at (1.2,\y) {$Z_\j^+$};
   \node[var,draw=rust,fill=rust!4] (v\j) at (4.72,\y) {$V_\j$};
   \node[var,draw=teal] (b\j) at (7.02,\y) {$B_\j$};
   \draw[dir] (z\j)--node[lab,above=1pt] {$\a$} (v\j);
   \draw[alt] (b\j)--node[lab,above=1pt] {$\b$} (v\j);
 }
 \node[var,draw=teal] (a) at (9.74,.07) {$A_i$};
 \draw[dir] (s)--node[lab,above=1pt] {$-\ell$} (z1);
 \draw[dir] (z1)--node[lab,left=1pt] {$-1$} (z2);
 \draw[dir] (z2)--node[lab,left=1pt] {$-1$} (z3);
 \draw[alt] (a)--node[lab,above right=-1pt] {$-2i$} (b1);
 \draw[alt] (a)--node[lab,below=2pt] {$-i$} (b2);
 \draw[alt,rounded corners=6pt] (b1.east)--(11.25,1.55)
       --node[lab,right=1pt] {$-1$} (11.25,-1.55)--(b3.east);
\end{tikzpicture}
\caption{Price inequalities for $k=3$ in an odd phase $\ell$.
An arrow $u\to v$ of label $\beta$ means $p_u\ge p_v+\beta$.
The search approaches the $V$'s from the left. On the right each
$A_i$ compares the two chains, using different offsets for odd and
even indices. The $U$ alternatives are omitted.}
\label{fig:chains}
\end{figure}

From $s_\ell$ the search sends at $d_\ell$ to $w_\ell$ and, upon
a tie, to $Z_1^\sigma$. All such right ports receive the negative
label. A reached $Z_j^\sigma$ sends at its own $f$-factor to every
tied alternative, again giving negative labels. A reached $U_X$
or $V_j$ sends only to its mate $g_X$ or $q_j$, where the branch
ends. The branch at $w_\ell$ ends at $h_\ell$. Hence there is no
collision and no other contact. The $A$'s and $B$'s can move only
passively. At an unreached $X$ the passive rule decreases its price
precisely when all tight alternatives in~\eqref{eq:maxprice} are
moving down. An unreached $U_X$ or $V_j$ cannot be passive because
its mate is unlabeled.

Along the chain starting at $Z_1^\sigma$ we obtain
\[
 \begin{aligned}
 p_{Z_j^\sigma}&\le\rho+j-1, &
 p_{V_j}&\le\rho+T+\sigma jL,\\
 p_{U_{Z_j^\sigma}}&\le\rho+j-1, &
 p_{U_{A_j}},\,p_{U_{B_j}}&\le\rho+j-1+\eta_\sigma .
 \end{aligned}
\]
Every reached $U$ or $V$ has equality in its corresponding bound,
since every switch on the path is tight. Conversely, as $\rho$
decreases it is impossible to pass such a bound while holding the
price fixed. Thus each of these prices stays constant until the
bound reaches it and then follows the bound, giving~\eqref{eq:motion}.
This argument also verifies the assumption $p_{U_X}>C$ up to the
terminal event. All $U$ prices start above $C$ and can decrease
only at equality with bounds at least $\rho\ge P_k-T=C+T$.
All $V$ prices stay above $C$ as well. Equation~\eqref{eq:maxprice}
therefore precludes openings. The choices at the other $d$-factors
remain tight since their alternatives can only decrease.

At $\rho=P_\ell-T$ the second entry in~\eqref{eq:motion} wins
for every $j$ since $T>2kL$. The augmentation changes only
$r_\ell t_\ell$. This proves~\eqref{eq:phaseprices} inductively.

\lead{Counting the changes.}
Once any $V_j$ is decreasing, its price exceeds $\rho+3k+1$
since $T-kL>3k+1$. The upper bounds on $p_{U_{A_i}},p_{U_{B_j}}$
therefore allow us to ignore these alternatives in computing $p_{A_i}$.
More explicitly, expand~\eqref{eq:maxprice} from $A_i$ through the
two chains $B_1,B_3,\ldots$ and $B_2,B_4,\ldots$. The $\delta_j$
links of offset $-1$ on the way to $B_j$ cancel the offset $\delta_j$
at $V_j$. All terms from $U$'s are at most $\rho+k+1$. Thus
\begin{equation}\label{eq:envelope}
      p_{A_i}+i=\max_j(p_{V_j}-c_{ij}),\qquad
       c_{ij}=\begin{cases}i&j\text{ odd},\\0&j\text{ even}.\end{cases}
\end{equation}

The $V_j$ start decreasing at $\rho=P_\ell-2\sigma jL$,
in increasing order of $j$ for $\sigma=1$ and decreasing order for
$\sigma=-1$. Between the arrivals of $V_j$ and $V_{j+1}$, in either
order, these are the two candidates in~\eqref{eq:envelope}. Indeed
the moving and stationary lists are monotone in opposite directions
by~\eqref{eq:motion} and $L>i$. For each $i$ the maximum switches
from the moving candidate to the stationary one at
\[
            \rho=P_\ell-\sigma\big((2j+1)L+c_{i,j+1}-c_{ij}\big).
\]
These $k$ values are distinct and strictly inside the interval.
The slope of $p_{A_i}$ changes there, as in Figure~\ref{fig:envelope}.

All prices are affine in $\rho$ during a single step of positive
primary length in this part of the phase. The lexicographic
perturbation may split events at the same primary value. It preserves
every strict primary comparison, and every tight switch used in the
argument implies equality of the primary prices including their
offsets. In particular~\eqref{eq:motion} and~\eqref{eq:envelope}
hold also on the interiors of the steps, by tightness and the zero
alternatives there. No step can pass across any of the displayed
slope changes. This gives at least $k(k-1)$ positive-length steps
in each of $k$ phases.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=.57cm,
    axis/.style={black!75,-{Latex[length=1.6mm]}},
    drop/.style={black!45,densely dotted},
    curve/.style={line width=1.12pt},
    lab/.style={font=\small,inner sep=2pt}]
 \draw[axis] (-1.12,-6.8)--(5.62,-6.8) node[right,lab] {$\tau$};
 \draw[axis] (-1.12,-6.8)--(-1.12,.66);
 \node[anchor=west,lab] at (-1.06,.54) {$p_{A_i}-(P_{\ell-1}-3L)$};
 \foreach \z in {0,1,2,3,4,5}{
   \draw[black!75] (\z,-6.76)--(\z,-6.95) node[below,lab] {$\z$};
 }
 \foreach \i/\colorname in {1/ink,2/teal,3/rust}{
   \draw[drop] (\i,-6.8)--(\i,-2*\i);
   \draw[black!75] (-1.07,-2*\i)--(-1.18,-2*\i)
       node[left,lab] {$-\the\numexpr2*\i\relax$};
   \draw[\colorname,curve] (-1,1-\i)--(\i,-2*\i)--(5,-2*\i)
       node[lab,right] {$i=\i$};
   \fill[\colorname] (\i,-2*\i) circle[radius=1.65pt];
 }
\end{tikzpicture}
\caption{Three different stops between two consecutive search labels.
Here $k=3$, $\ell$ is odd, and $\tau=P_\ell-5L-\rho$ runs from
$-L$ to $L$ between reaching $V_2$ and $V_3$. In the portion shown,
each curve equals $-2i+\max\{0,i-\tau\}$. The price of $A_i$ stops
decreasing at $\tau=i$.}
\label{fig:envelope}
\end{figure}

\fi

\FloatBarrier
\iffullpaper\else\clearpage\fi
\phantomsection

\end{document}